\documentclass[a4paper,11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{tikz-cd}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,0,114}
\usepackage[colorlinks=true,allcolors=linkblue,pdfauthor={Yexu Xing},pdftitle={The quantum period of X(5,5/3) and the Laurent mirror on P7}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\X}{\mathcal X}
\newcommand{\PP}{\mathbb P}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\CC}{\mathbb C}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\pt}{[\mathrm{pt}]}
\newcommand{\GW}{\widehat G_{\X}}
\newcommand{\unit}{\mathbf 1}
\title{The quantum period of \(X_{5,5/3}\)\\ and the Laurent mirror on \(P_7\)}
\author{Yexu Xing}
\date{}
\begin{document}
\makeatletter{\centering{\LARGE\@title\par}\medskip{\large\@author\par}}\makeatother
\smallskip
\begin{abstract}
We compute the regularized quantum period of the canonical stack of the del Pezzo surface of degree \(5/3\) with five singularities of type \(\frac13(1,1)\). We prove that this period, with an independent parameter for each age-\(2/3\) twisted sector, equals the classical period of the mirror family of Laurent polynomials with Newton polygon \(P_7\). A Pfaffian presentation and quasimap wall-crossing express the point descendants in terms of finite Weyl sums. Refined pullbacks determine the shifts in the sector parameters, and a count of curves through a general point matches the cyclic labels. Whipple's terminating transformation identifies the Weyl sums with Laurent constant terms, giving a finite formula for every coefficient of the common period.
\end{abstract}

\section{The period comparison}\label{sec:question}
Write \(X=X_{5,5/3}\) for the \(\mathbb Q\)-Gorenstein rigid complex del Pezzo surface with \(K_X^2=5/3\) and five singularities of type \(\frac13(1,1)\), the scalar quotient of \(\CC^2\) by the cube roots of unity. Write \(\X\) for its canonical smooth Deligne--Mumford stack. A toric degeneration of \(X\) singles out polygon 7 in the classification of Corti and Heuberger \cite[\S7, Table~4]{CH}. Conjecture B of Akhtar et al.\ predicts that a family of Laurent polynomials on this polygon encodes the genus-zero point descendants of \(\X\) \cite[Conjecture B]{ACH}. Oneto and Petracci explicitly exclude \(X_{5,5/3}\) from their period comparison \cite[Theorem~2.2]{OP}.

We use the canonical stack and coarse cotangent-line descendants in the convention of Oneto--Petracci. Write \(x_i\) for the coefficient of the age-\(2/3\) unit at the \(i\)-th quotient point. The points carry the cyclic ordering of the pentagon construction below, determined up to rotation and reflection. Throughout, say that two labels are nonadjacent if their cyclic distance is two. For Laurent torus coordinates \(z,w\) put
\[
 (u_1,u_2,u_3,u_4,u_5)=
 \left(z,w,\frac{1+w}{z},\frac{1+z+w}{zw},\frac{1+z}{w}\right),
 \qquad f_{\boldsymbol x}=\sum_i(u_i u_{i+1}+x_i u_i).
\]
Write \(\CT\) for the coefficient of \(z^0w^0\). The Newton polygon of \(f_{\boldsymbol x}\) is \(P_7\) in the lattice coordinates of Section~\ref{sec:laurent}.
\begin{theorem}\label{thm:main}
With cyclic labels matched up to a symmetry of the pentagon,
\[
 \widehat G_{\X}(\boldsymbol x;t)
 =\pi_{f_{\boldsymbol x}}(t)
 =\sum_{d\ge0}\CT(f_{\boldsymbol x}^{\,d})\,t^d
 \quad\text{in }\mathbb Q[x_1,\ldots,x_5][[t]] .
\]
Each coefficient is given by the finite sum \eqref{eq:sum}. In particular,
\[
 \widehat G_{\X}(\boldsymbol0;t)
 =1+10t^2+60t^3+690t^4+7180t^5+79900t^6+905100t^7+O(t^8).
\]
\end{theorem}
Our proof starts with the five Pfaffians of Corti--Heuberger \cite[\S3.3]{CH}. They cut out a locus of codimension three that also arises by Laurent inversion \cite[Example~10.3]{CKP}. By lifting their entries to minors of a two-row matrix, we obtain five equations of codimension five in a larger representation. Five additional coordinates let the quasimap mirror map reach all five sector directions. A choice of intermediate hypersurface makes the hypotheses of the two successive quasimap comparisons verifiable. Whipple's terminating transformation then identifies the resulting Weyl sum with a Laurent constant term. The sectors present a further issue. Some defining equations have negative integral degree, so we compute their contributions on the fixed locus before pushing forward by evaluation. Each sector has five contributions whose coefficients sum to seven. A separate degree-two point count on the degree-five del Pezzo surface recovers this shift and identifies the cyclic ordering through the identity
\begin{equation}\label{eq:main}
 [t^2]\widehat G_{\X}(\boldsymbol x;t)=
 2\left(5+\sum_i x_i+\sum_i x_i x_{i+2}\right).
\end{equation}
Lian, Liu and Yau used localization on stable-map graph spaces to relate Gromov--Witten invariants to hypergeometric series~\cite{LLY1}. In their mirror principle, a change of variables and an exponential factor identify linked series under the asymptotic hypotheses of~\cite[Theorem~6.6]{LLY2}. For the orbifold \(\X\), the fixed-locus residues determine the five twisted-sector shifts in Zhou's quasimap wall-crossing formula~\cite{Zhou}, and the string equation gives the exponential factor from the ordinary unit.

Sections~\ref{sec:five-extended}--\ref{sec:comparison-proof} give the all-degree argument. Section~\ref{sec:cubic} counts the first untwisted descendant directly. Section~\ref{sec:pf} derives a differential equation for the common zero-parameter period. Proposition~\ref{prop:all-pentagon} extends the constant-term formula to arbitrary nonnegative powers of the pentagon variables. Section~\ref{sec:scope} illustrates this extension and gives conditions for reusing the change of polarization and the quadratic determination of the mirror shift.

\section{Curves through a general point}\label{sec:geometry}
At each quotient point the two nonidentity elements have ages \(2/3\) and \(4/3\), the sums of their fractional tangent weights. Let \(\unit_i\) be the unit of the age-\(2/3\) sector. With \(v=\sum x_i\unit_i\) and \(\beta\) an effective nonzero curve class, put
\[
 A(\beta)=-K_X\cdot\beta,\qquad d=A(\beta)+k/3.
\]
The regularized quantum period in the convention of \cite[Definition~3.2 and Example~3.7]{OP} is
\begin{equation}\label{eq:gw}
 \GW(\boldsymbol x;t)
 =1+\sum_{\substack{\beta,\ k\\ d\in\ZZ,\ d\ge2}}
 \frac{d!}{k!}\,
 \big\langle \underbrace{v,\ldots,v}_{k},\pt\,\psi^{d-2}
 \big\rangle^{\X}_{0,k+1,\beta}\, t^d .
\end{equation}
Here \(\beta\) ranges over nonzero effective classes and \(k\) over nonnegative integers. The last marking is untwisted and \(\psi\) is its coarse cotangent-line class. The brackets denote integrals of the indicated insertions on the virtual class of genus-zero representable twisted stable maps, with evaluation at the rigidified inertia stack \cite[\S3.1]{OP}. A general smooth point represents \(\pt\). The virtual complex dimension of this component is
\[
 (\dim_{\CC}\X-3)+(k+1)+A(\beta)-\tfrac23 k
 = A(\beta)+k/3=d .
\]
Here the sector ages have already been subtracted, so their fundamental classes impose no further codimension. The ordinary point has codimension two, leaving exactly \(d-2\) powers of \(\psi\). At \(d=2\) only the primary incidence condition remains.

\paragraph{The pentagon model.}
Let \(S\) be the smooth degree-five del Pezzo surface and \(D_1,\ldots,D_5\) an anticanonical cycle of lines on \(S\), with \(D_i\) meeting \(D_{i+1}\). Each line is a \((-1)\)-curve. Blow up the five vertices of the cycle by \(p:Y\to S\), with exceptional curves \(E_j\). The strict transforms \(D'_i\) are disjoint \((-3)\)-curves. Contracting them by \(g:Y\to X\) gives the five quotient points in cyclic order \cite[\S2.2.3]{CH}. Set \(H=-K_S=\sum D_i\). Adjunction gives \(K_Y=g^*K_X-\tfrac13\sum D'_i\), whence
\begin{equation}\label{eq:degree}
 g^*(-3K_X)=2p^*H-\sum_j E_j .
\end{equation}
In particular each \(g(E_j)\) has degree \(1/3\) and joins consecutive quotient points.

\begin{lemma}\label{lem:degrees}
Suppose an irreducible curve on \(X\) passes through a general point and has anticanonical degree at most two. Let \(B\) be its image on \(S\) under the birational correspondence, \(h=H\cdot B\), and \(M\) the sum of its multiplicities at the five vertices. Its degree is \((2h-M)/3\). The possibilities for \((h,M)\) are \((2,0),(3,0),(3,1),(4,2)\). In particular the degree is at least \(4/3\).
\end{lemma}
\begin{proof}
The degree follows from \eqref{eq:degree}. Each vertex contributes at least its multiplicity to intersection with each of the two boundary branches, so \(2M\le h\) and \(h\le4\). We use the plane model \(S=\operatorname{Bl}_{4}\PP^2\) with pullback of a line \(\ell\) and exceptional curves \(e_1,\ldots,e_4\). The ten lines are the \(e_j\) and the transforms \(\ell-e_i-e_j\) for \(i<j\). They are the degree-one curves and can be avoided by the general point. Indeed, Hodge index and adjunction give square \(-1\) for any integral curve of degree one, and enumeration in the plane basis gives this list.

For \(h=2,3,4\), adjunction and Hodge index give
\(h-2\le B^2\le h^2/5\) and \(B^2\equiv h\pmod2\). Thus \(B^2=h-2\) in all three cases, and the integral curve \(B\) has arithmetic genus zero and is smooth. For clarity, the moving classes are listed below. Indices within a row are distinct and range from 1 to 4.
\[
\begin{array}{ccl}
 h&B^2&\text{classes of } B\\ \midrule
 2&0& \ell-e_i,\quad 2\ell-\sum e_j\\
 3&1& \ell,\quad 2\ell-e_i-e_j-e_k\\
 4&2& H-J,\quad J\text{ any of the ten lines}.
\end{array}
\]
To obtain the list, write \(B=b\ell-\sum c_j e_j\) with \(c_j\ge0\).
Then \(\sum c_j=3b-h\), \(\sum c_j^2=b^2-h+2\), and
\((3b-h)^2\le4(b^2-h+2)\). For \(h=2,3,4\) this leaves respectively \(b=1,2\), \(b=1,2\), and \(b=2,3\). Substitution gives the displayed classes. The same equations at \(h=1\), with \(B^2=-1\), give the six nonexceptional lines.

The degree-two systems on \(S\) are the five base-point-free conic pencils. Their fibers through the vertices form a finite union that the general point avoids. Thus \(M=0\) if \(h=2\). For \(h=3\) we have \(M\le1\), and for \(h=4\) the degree bound forces \(M=2\).
\end{proof}

\begin{theorem}\label{thm:quadratic}
For the five sector variables in cyclic order, the coefficient of \(t^2\) in \(\GW\) is
\[
 10+2\sum_i x_i+2\sum_i x_ix_{i+2}.
\]
\end{theorem}
We first determine the curves through a general ordinary point \(q\), then decide which of them support a stable map with the prescribed markings.

\begin{lemma}\label{lem:pentagon-incidence}
In the notation of Lemma~\ref{lem:degrees}, the strict transforms of the curves with \((h,M)=(2,0)\) meet the \(D'_i\) in the five nonadjacent pairs, once per pair. Those with \((3,1)\) meet a single \(D'_i\), once per index. There are five curves with \((4,2)\), all disjoint from the \(D'_i\). A curve with \((3,0)\) meets three distinct \(D'_i\). Every contact in this list is transverse.
\end{lemma}
\begin{proof}
One may label a pentagon in the plane model by
\[
 (D_1,D_2,D_3,D_4,D_5)=
 (e_1,\ell-e_1-e_2,\ell-e_3-e_4,e_3,\ell-e_1-e_3).
\]
The pentagon construction gives the unique member of this \(\mathbb Q\)-Gorenstein deformation family \cite[\S2.2.3]{CH}. The incidence assertions below can be read off by intersecting the classes in the proof of Lemma~\ref{lem:degrees} with these five lines. For \(h=2\) the five intersection vectors are the cyclic shifts of \((1,0,1,0,0)\). For \(h=3\) they are the cyclic shifts of \((0,1,1,0,1)\). Each system of degree three is a plane net. For a conic system through three base points the associated birational map is the quadratic plane transformation centered at those points.

When \(h=2\), the member through \(q\) of each pencil meets precisely two disjoint \(D_i\), transversely. They give the five nonadjacent pairs. When \(h=3\) and \(M=0\) the strict transform meets three distinct \(D'_i\). When \(M=1\), the vertex must be the intersection of the unique adjacent pair among the three lines of intersection number one. In the plane of the net the two lines map to distinct lines. Their intersection is away from the centers of the contraction since no three of the ten lines on \(S\) are concurrent. There is a unique line through the image of the vertex and the image of \(q\). Its transform meets only the remaining \(D'_i\), transversely. Each \(i\) occurs exactly once.

For \(h=4,\ M=2\), smoothness gives two distinct vertices and their four boundary incidences exhaust \(H\cdot B\). If \(J\) in \(B=H-J\) belongs to the pentagon, then \(B\cdot J=2\) while the two neighbors of \(J\) have intersection zero, so the required vertices cannot occur. For each of the five other \(J\), exactly one pentagon line meets \(J\). The four remaining lines form a path, each with intersection one. The unique disjoint pairing along this path determines the two vertices. The linear system \(|H-J|\) is pulled back from \(|\mathcal O(1,1)|\) under a birational map to \(\PP^1\times\PP^1\). Indeed, choosing a plane presentation with \(J=e_4\), the two pencils have classes \(\ell-e_4\) and \(2\ell-\sum e_i\), of mutual intersection one and sum \(H-J\). Such a presentation exists for every line by permutation and quadratic plane transformations. The four path lines map to distinct lines in alternating rulings. The two chosen vertices map to opposite corners, so they prescribe an ordinary pencil of \((1,1)\)-curves. The blowdown centers miss these corners (a contracted line through a corner on \(S\) would give three concurrent lines). The member through a general \(q\) is smooth and avoids the other centers. Its transform on \(Y\) misses all \(D'_i\).

\end{proof}

\begin{lemma}\label{lem:degree-two-maps}
Fix a general ordinary point \(q\). Consider the maps in \eqref{eq:gw} with \(d=2\) whose ordinary marking maps to \(q\). With no junior marking there are five isomorphism classes. With one there is one for each specified sector, and with two there is one for each ordered nonadjacent pair. These exhaust the fiber. All the maps are embeddings of smooth rational orbicurves.
\end{lemma}
\begin{proof}
In any stable map through \(q\) there is a positive-degree component through it, even if the ordinary marking lies on a contracted component. Call its image the main curve. Its degree is at least \(4/3\) by Lemma~\ref{lem:degrees}, so it is covered once and \(k\le2\). Its contacts are those of Lemma~\ref{lem:pentagon-incidence}.

A transverse intersection with \(D'_i\) forces a stacky marking or a stacky node on the corresponding branch. Locally the blow-up of the origin in \(\mathbb A^2\) maps to the minimal resolution of \(\mathbb A^2/\mu_3\) by cubing the normal coordinate to the exceptional line. A transverse branch, with base parameter \(s\), lifts uniquely up to isomorphism after \(s=z^3\). In a local trivialization the lift has the form \(z\mapsto (z,z\,h(z^3))\) for a regular local function \(h\). Its tangent has character one, so a marking there contributes the age-\(2/3\) sector.

At a forced contact with no marking on the main component, the attached subtree must carry positive degree or at least two markings. A tree of contracted rational components with one attaching point needs two markings for stability. Distinct contacts on the main component lead into disjoint subtrees because the dual graph is a tree. The ordinary marking is over \(q\), away from these contacts. To track the degree available for such subtrees, let \(c\) be the number of transverse contacts and let \(A_{\rm main}=(2h-M)/3\). The residual degree is \(2-k/3-A_{\rm main}\). Lemma~\ref{lem:pentagon-incidence} gives
\[
\begin{array}{c|cccc}
(h,M)&(2,0)&(3,1)&(3,0)&(4,2)\\ \midrule
c&2&1&3&0\\
3(2-A_{\rm main})&2&1&0&0 .
\end{array}
\]
For the first two columns the residual degree is \((c-k)/3\), so \(k\le c\). At most \(k\) contacts can receive a marking, whether on the main component or in an attached tree. Each of the other contacts needs a positive subtree of degree at least \(1/3\), since \(-3K_X\) is Cartier. If \(k<c\), these \(c-k\) subtrees exhaust the available degree. Each has degree exactly \(1/3\), and none carries a marking. The only curves of degree \(1/3\) are the \(g(E_j)\): for any other nonboundary image on \(S\), \(2M\le h\) gives degree at least \(h/2\). A degree-one cover of \(g(E_j)\) needs contacts at both of its distinct ends. After it attaches at one end, the other end has neither a marking nor degree left in its subtree. Contracted components cannot supply such an end. This excludes \(k<c\) in the first two columns. For \(h=3,M=0\) the whole degree two is already used and three contacts remain unmarked. For the surviving cases, every forced contact has its own marking. Distinctness of their images and stability exclude contracted trees.

Give the normalization of the coarse curve the order-three root stack structure at each forced contact. On the complement of these points its lift is fixed by the coarse map, since the image lies in the smooth locus of \(X\). On an \'etale neighborhood of each contact the local formula above gives a representable closed immersion. The local lifts agree on the punctured neighborhoods by unique isomorphisms, since evaluation there has trivial stabilizer. Descent gives the claimed embedding, unique up to isomorphism. Ordering the two contacts orders the corresponding nonadjacent pair.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quadratic}]
Let \(C\) be one of the embedded curves in Lemma~\ref{lem:degree-two-maps}. Its \(k\) junior markings have order three, and its ordinary marking maps to \(q\). The map has trivial automorphism group. Its normal line \(N\) has weight one at the stacky markings and degree
\[
 \deg N=(2-k/3)-(2-2k/3)=k/3.
\]
On the coarse \(\PP^1\) the pushforward of \(N\) therefore has degree zero (subtract \(1/3\) at each marking). The coarse pushforward of \(T_C\) is \(\mathcal O(2-k)\). The tangent--normal sequence now gives \(H^1(C,f^*T_{\X})=0\) for the embedding \(f\), and lifts sections of \(N\) to deformations of the map. A nonzero constant section of the coarse normal line supplies the normal direction at \(q\). Moving the ordinary marking supplies the tangent direction. The virtual class agrees locally with the ordinary class, and evaluation is transverse at every point over \(q\). Each map therefore contributes one. There are five maps for \(k=0\), one for each specified point for \(k=1\), and one for each ordered nonadjacent pair for \(k=2\). The factor \(2!/k!\) in \eqref{eq:gw} now gives the formula.
\end{proof}

\begin{proposition}\label{prop:fiber}
Let \(F\) be the class of a smooth general fiber of one of the five rulings of \(X\). For every integer \(m\ge1\),
\[
 \left\langle\pt\,\psi^{2m-2}\right\rangle^{\X}_{0,1,mF}
 =\frac{1}{(m!)^2}.
\]
The point descendants in class \(mF\) with any twisted insertions vanish.
\end{proposition}
\begin{proof}
The ordinary pencils in the \(h=4\) case give the rulings \cite[proof of Proposition~18]{CH}. Blowing up the two corners removes the base points and every \(D'_i\) maps to a point. A general fiber lies in the smooth locus and has anticanonical degree two. The composite of a stable map of class \(mF\) with the ruling has degree zero. Every component thus maps into the fiber containing the ordinary point. A general such fiber has trivial isotropy, so twisted insertions are impossible there.

Over the smooth fibers the fibration is a \(\PP^1\)-bundle locally in the \'etale topology. In a trivialization the moduli of vertical maps is the product of the base with the degree-\(m\) stable-map space of \(\PP^1\). The horizontal obstruction is \(H^1(C,\mathcal O_C)=0\) for a genus-zero tree, and \(\PP^1\) is convex. The point insertion fixes the base and imposes a point in the fiber. The cotangent line is pulled back from the moduli of fiber maps. The desired integral is thus the one-point descendant on \(\PP^1\). In its small \(J\)-function the degree-\(m\) unit coefficient is \(z^{-2m}/(m!)^2\) in the normalization with constant term one. This follows by setting the hyperplane class to zero in \(\prod_{j=1}^{m}(H_{\PP^1}+jz)^{-2}\) \cite[Example following Theorem~1]{Giv}. This coefficient pairs with the point class and selects \(\psi^{2m-2}\).
\end{proof}

\section{The Laurent family on \texorpdfstring{\(P_7\)}{P7}}\label{sec:laurent}
In the lattice of monomials \(x^r y^s\) the vertices in Table~4 of \cite{CH}, in cyclic order, are
\[
 (2,1),\ (1,2),\ (-1,2),\ (-2,1),\ (-2,-1),\ (-1,-2),\ (1,-1)
 .
\]
Here \(x,y\) are torus coordinates, independent of the sector variables \(x_i\).
Use \(z=x,\ w=y^{-1}\). Define five functions, with cyclic subscripts, by
\[
 (u_1,u_2,u_3,u_4,u_5)
 =\left(z,w,\frac{1+w}{z},\frac{1+z+w}{zw},\frac{1+z}{w}\right).
\]
They satisfy \(u_i u_{i+2}=1+u_{i+1}\). Write \(b_i=u_i u_{i+1}\).
\begin{proposition}\label{prop:family}
The maximally mutable Laurent polynomials of \(P_7\) with zero constant term and \(T\)-binomial edge coefficients are parametrized by
\[
 f_{\boldsymbol a}=\sum_{i=1}^5 (b_i+a_i u_i),\qquad \boldsymbol a\in\CC^5.
\]
\end{proposition}
\begin{proof}
We use the mutation and edge conventions preceding Conjecture B in \cite{ACH}. In two dimensions the width of an edge is its lattice length and its height is the absolute value of the primitive integral normal on that edge. A primitive mutation removes a segment of length one from each layer per unit of negative height. On Laurent polynomials this requires divisibility of the layer at height \(-j\) by \((1+s)^j\) in its edge coordinate \(s\). Maximal mutability requires a Laurent transform along every successive polygon mutation.

Here are the coefficients of \(z^r w^s\). A dash denotes a lattice point outside the polygon.
\[
\begin{array}{c|ccccc}
 s\backslash r &-2&-1&0&1&2\\ \midrule
 2 &-&1&-&-&-\\
 1 &1&1+a_3&a_2&1&-\\
 0 &2&1+a_3+a_4&0&a_1&-\\
 -1&1&2+a_4&1+a_4+a_5&1+a_5&1\\
 -2&-&1&2&1&-
\end{array}
\]
The two width-two, height-two edges have coefficients \(1,2,1\). Each other edge has width one and height three, with unit endpoint coefficients. Thus the only possible mutation directions are at the negative \(z\)- and \(w\)-layers, with a single primitive segment in either case. For fixed boundary and zero constant term there are seven interior coefficients. Each layer at \(-1\) must vanish at \(-1\) in the other variable. The two conditions are independent, since each involves an interior coefficient absent from the other. They leave at most five free coefficients.

Changing the chart \((u_i,u_{i+1})\) to \((u_{i+1},u_{i+2})\) exchanges \(u_i\) with \((1+u_{i+1})/u_i\) and interchanges the axes. Going back one chart gives the other mutation, up to lattice coordinates. Reversing the primitive edge coordinate changes \(1+s\) to \(s^{-1}(1+s)\), which gives a lattice shear. In each new chart the same table holds with cyclically relabeled parameters. Thus the two directions exhaust the possible mutations at every stage, and all transforms are Laurent. The entries at \((1,0),(0,1),(-1,1),(-1,-1),(1,-1)\) recover \(a_1,\ldots,a_5\), respectively, by subtracting the displayed constants. Our family is therefore an affine subspace of dimension five in the affine space cut out by the two necessary layer conditions. Since the latter has dimension at most five, the two spaces coincide.
\end{proof}

\section{Coefficients of the Laurent period}\label{sec:coeff}
Let \(\CT\) take the coefficient of \(z^0w^0\). The classical period of \(f\) is the formal series \(\pi_f(t)=\sum_{n\ge0}\CT(f^n)t^n\). For a function Laurent in two consecutive charts, expansion in the exchanged coordinate shows that only power zero can contribute to the constant term. Its coefficient in the unchanged coordinate is preserved. In particular the constant-term functional is cyclically invariant on expressions in the \(u_i\).

\begin{theorem}\label{thm:all}
For each \(n\ge0\) the coefficient of \(t^n\) in \(\pi_{f_{\boldsymbol a}}\) is the finite sum
\begin{equation}\label{eq:sum}
 \sum_{\substack{\boldsymbol p,\boldsymbol k\in\ZZ_{\ge0}^5\\
                  \sum_i(p_i+k_i)=n}}
 \frac{n!\prod_i a_i^{k_i}}{\prod_i p_i!\,k_i!}
 \sum_{\substack{r,s\ge0\\r+s\le N_4}}
 \frac{N_4!}{r!\,s!\,(N_4-r-s)!}
 \binom{N_5}{A-r}\binom{N_3}{B-s},
\end{equation}
where \(N_i=p_{i-1}+p_i+k_i\), \(A=N_3+N_4-N_1\), and \(B=N_4+N_5-N_2\). The inner indices are integers and binomial coefficients with lower index outside the usual range are zero.
\end{theorem}
\begin{proof}
Choose \(p_i\) copies of \(b_i\) and \(k_i\) copies of \(a_i u_i\) in the multinomial expansion. The remaining Laurent monomial in the five functions is \(\prod_i u_i^{N_i}\). Its constant term is the coefficient of \(z^A w^B\) in
\[
 (1+w)^{N_3}(1+z+w)^{N_4}(1+z)^{N_5}.
\]
Taking \(z^rw^s\) from the middle factor gives the inner sum.
\end{proof}

\paragraph{The first comparison.}
The relation \(u_i u_{i+2}=1+u_{i+1}\) gives \(\CT(u_i u_{i+2})=1\). In adjacent coordinates, both \(u_i^2\) and \(b_i\) are monomials with zero constant term. Set \(U=u_{i+1}\) and \(V=u_{i+2}\). Then
\[
 b_i=U(1+U)/V,\qquad b_{i+2}=V(1+V)/U.
\]
Hence \(\CT(b_i b_{i+2})=1\). Squares of \(b_i\) and products of neighboring \(b_i\)'s have constant term zero, since \(b_i b_{i+1}=u_{i+1}^2(1+u_{i+1})\). For \(b_i u_j\) the two factors sharing a chart give zero when \(j=i,i+1\). The exchange relation gives a positive power times \(1+u_\ell\) for \(j=i-1,i+2\). For \(j=i+3\), it gives \(\CT(b_i u_{i+3})=\CT(u_i(1+u_{i+2}))=1\). Counting ordered products in the square gives
\[
 \CT(f_{\boldsymbol a}^2)=2\left(5+\sum_i a_i+\sum_i a_i a_{i+2}\right)
\]
in Laurent cyclic order. Theorem~\ref{thm:quadratic} computes the geometric coefficient in the cyclic order of the contracted boundary curves.

For example, setting all \(a_i=0\) in \eqref{eq:sum} gives
\[
 \pi_{f_{\boldsymbol 0}}(t)
 =1+10t^2+60t^3+690t^4+7180t^5+79900t^6+905100t^7+O(t^8).
\]
Setting \(a_1=1\) and the other parameters to zero changes \(10\) to \(12\). Thus the numerical specialization depends on a choice of parameters.

\paragraph{Fiber multiples inside the Laurent expansion.}
In the \(U,V\) chart above, \(\CT(b_i^r b_{i+2}^s)\) vanishes unless \(r=s\), since the monomial prefactor has exponents \(r-s,s-r\) and all remaining exponents are nonnegative. For \(r=s\) the constant term is one. Thus, for each of the five unordered pairs \(\{i,i+2\}\),
\[
 \pi_{b_i+b_{i+2}}(t)=\sum_{m\ge0}\binom{2m}{m}t^{2m}
 =(1-4t^2)^{-1/2}.
\]
The positive-degree terms equal the regularized contributions \((2m)!/(m!)^2\) of any one ruling in Proposition~\ref{prop:fiber}. These account for all five untwisted contributions in degree two. In degree four the five pairs give \(5\binom42=30\) of the Laurent coefficient \(690\). The other classes in \eqref{eq:gw} contribute the remaining \(660\) in total by Theorem~\ref{thm:main}.

\section{Five independent sector coordinates}\label{sec:five-extended}

We use a quasimap presentation of \(\X\). A quasimap to an affine quotient is a principal bundle on the source curve with a section of its associated affine bundle; the section lands in the semistable locus away from finitely many base points. The small \(I\)-function sums the localization residues of parameterized genus-zero quasimaps having a single possible base point. The stable-map \(J\)-function records descendants with one distinguished output marking. We use their normalizations with constant term one. The function of the presentation below is to supply independent input variables when passing from \(I\) to \(J\).

We work with consecutive minors in the order \(12,23,34,45,51\) and the
five chords in the order \(13,14,24,25,35\). Let
\(\theta=(1,1,1,1,1)\), \(T_0=(\mathbb C^*)^5\), and let
\[
 (c_1,c_2,c_3,c_4,c_5)
 =\bigl((1,1,0,1,0),(1,0,1,1,0),(1,0,1,0,1),
        (0,1,1,0,1),(0,1,0,1,1)\bigr).
\]
Write \(R=(\mathbb C^*)^5\), with character basis \(\eta_l\), and put
\(G'=\mathrm{SL}_2\times T_0\times R\). Our affine representation is
\(U'=(\mathbb C^2)^5\times\mathbb A_y^5\times\mathbb A_r^5\).
The column \(v_l\) is standard for \(\mathrm{SL}_2\) and has scalar
character \(c_l+\eta_l\). The coordinates \(y_j,r_l\) have characters
\(e_j,\eta_l\), respectively. For cyclic subscripts, put
\[
 M_l=\epsilon_l y^{c_l+c_{l+1}}r_lr_{l+1},\qquad
 \epsilon_1=\cdots=\epsilon_4=1,\quad \epsilon_5=-1,\qquad
 F_l=\det(v_l,v_{l+1})-M_l .
\]
Set \(H'=V(F_1)\) and \(W'=V(F_1,\ldots,F_5)\). The minus sign on the
fifth monomial reverses the orientation of the \(15\) entry in the
Corti--Heuberger matrix \cite[\S3.3]{CH}. The action of \(G'\) is faithful: fixing a
configuration with \(y_j,r_l\ne0\) forces both scalar torus elements
to be one, and two independent columns then determine the
\(\mathrm{SL}_2\) element.

\paragraph{Regularity and stability.}
The five equations are a regular sequence in \(\mathbb A^{20}\).
Indeed, in a fiber over \((y,r)\) with \(M_1\ne0\), normalize
\(v_1=(1,0), v_2=(0,M_1)\) modulo \(\mathrm{SL}_2\).
Put \(v_3=(\alpha,b),v_4=(c,d),v_5=(a,\delta)\), with
\(\alpha=-M_2/M_1,\ \delta=-M_5\).
In these four scalar variables the equations are
\(\alpha d-bc=M_3\) and \(c\delta-da=M_4\).
A common irreducible factor must be independent of \(a,b\) and divide
both \(c,d\). Thus the fiber has dimension at most five, including its
three-dimensional frame. Cycling columns treats any nonzero \(M_l\).
When all \(M_l=0\), the column locus has dimension at most six:
five nonzero collinear columns have six parameters, and a proper
support of size \(j\) in \(s\) cyclic blocks has \(j+s\le5\)
parameters. The monomials have no common variable, so their common
zero locus in the ten-dimensional base has codimension at least two.
It follows that the common zero locus of the \(F_l\) has dimension
at most fifteen. The five-generator height bound gives the reverse
inequality on every component. This proves regularity, including the
regularity of the four remaining equations on \(H'\).
Every component meets the open with all \(y_j,r_l\ne0\), by the same
dimension bounds on the coordinate hyperplanes. On that open one
eliminates \(d\) and obtains
\(a(M_3+bc)=\alpha\delta c-\alpha M_4\).
This primitive polynomial is irreducible in \(a\) over the Laurent
base ring with \(b,c\) adjoined. The complete intersection is therefore
generically reduced and Cohen--Macaulay, and is an integral affine
variety. The same argument with \(r_l=1\) gives the unextended lift.

For the nonabelian step choose a rational \(\chi\) sufficiently close to
\(\theta\) in the open Corti--Heuberger chamber, with
\(\chi_5<\min_{j<5}\chi_j\). Choose it off the proper spans of supports
of \(T_0\)-weights of the \(y_j\) and all the minors. In the character
space of the maximal torus \(\operatorname{diag}(s,s^{-1})\times T_0\),
also avoid the proper intersections of the zero diagonal-weight
hyperplane with spans of coordinate-weight supports. Clear denominators
after all rational perturbations. Use the extended character
\(\chi_N=(\chi,N,\ldots,N)\) for \(N>\sum_j\chi_j\).
If \(r_l=0\), the only weight supplying a positive \(\eta_l\)
coordinate in a support cone of \(U'\) is that of a column entry with
base weight \(c_l\). Its base weights sum to three. Thus this cone
cannot contain \(\chi_N\), even after restricting to the maximal torus.
On the locus where every \(r_l\ne0\), division of \(v_l\) by \(r_l\)
identifies the equations with the unextended ones. On that open
the auxiliary torus scales only its own invertible coordinates.
To check the global semi-invariant criterion, take an old nonvanishing
semi-invariant of weight \(n\chi\). Lift it to a semi-invariant on
the affine representation using reductivity. After substituting
\(v_l/r_l\) for \(v_l\), multiply by \(\prod_l r_l^{nN}\).
The result is regular globally because each column occurrence uses
three units of total base weight, so its exponent in every monomial
is at most \(n\sum_j\chi_j/3\). The same argument works for the
perturbed torus character below. Conversely, setting \(r_l=1\)
restricts an extended semi-invariant to an old one. Thus
semistability for either group is exactly the old condition.
The quotient of \(W'\) is the canonical stack: in the unextended model
the \(\mathrm{SL}_2\) invariants are the ten minors with their Pl\"ucker
relations, by the first and second fundamental theorems for \(\mathrm{SL}_2\). The Reynolds operator shows that quotienting by the five invariant equations commutes with taking invariants. Substitution of the five consecutive minors then gives the
Corti--Heuberger matrix. A rank-one matrix has vanishing minors and
at least one missing \(y_j\), hence is unstable. Over rank two the
minors give a principal \(\mathrm{SL}_2\)-bundle, trivialized wherever
a chosen minor is nonzero. Hence the stable quotient is the Cox stack
of the Pfaffian surface. In this chamber its stable charts are smooth
and have trivial stabilizer except at the five points of type
\(\frac13(1,1)\) \cite[\S3.3]{CH}. The stabilizer there acts freely
off the origin in the local chart, so these are precisely the
canonical quotient charts. The coarse morphism of this separated
Deligne--Mumford stack is proper, and the coarse space is projective.
The affine GIT quotient of \(W'\) is a point, since the diagonal one-parameter subgroups
of \(T_0\) and \(R\) together give every affine coordinate positive weight.

The intermediate hypersurface is needed for stability. In \(U'\), set all columns to zero and all \(y_j,r_l\) to one. A monomial in \(y,r\) of weight a positive integral multiple of \(\chi_N\) is nonzero there, yet the whole \(\mathrm{SL}_2\) fixes the point. On \(H'\) the same point would have to satisfy \(0=\det(v_1,v_2)=M_1=1\). We check that the first equation excludes the other unstable rank configurations that could obstruct the second comparison. In the
unextended hypersurface \(H=V(F_1|_{r=1})\), a semistable point for
the maximal torus cannot have \(v_1=v_2=0\). Otherwise some \(y_j=0\)
with \(j<5\), since \(M_1|_{r=1}\) involves precisely those four
variables. Each remaining column weight has fifth coordinate one;
no supported weight then has \(j\)-th coordinate larger than its fifth.
This contradicts \(\chi_j>\chi_5\). The determinant equation consequently
has surjective differential on the torus-semistable locus. By genericity
of \(\chi\) a proper face whose relative interior contains \(\chi\)
could only span the entire zero-diagonal hyperplane. Its supported
weights would all be \(y\)-weights, so all \(y_j\ne0\). But
\(\det(v_1,v_2)\ne0\) then gives column weights of both diagonal
signs. The hyperplane cannot support the cone. This proves that
torus-semistability equals stability. For \(G=\mathrm{SL}_2\times T_0\)
on \(H\), a rank-at-most-one point has \(M_1=0\), and its only nonzero
invariants are \(y\)-coordinates missing at least one direction.
Every \(G\)-semistable point therefore has rank two. The principal
bundle and the generic character on the invariant quotient show that
\(G\)-semistability equals stability; smoothness follows also from the
torus check. These properties carry over to \(H'\). Centralizers of
semisimple elements of \(G'\) are connected, by the corresponding
fact for \(\mathrm{SL}_2\). The hypersurface \(H'\) has trivial Picard
group: invert the top entry of \(v_1\) and eliminate one entry of
\(v_2\) to obtain a factorial ring. The inverted entry generates a
prime ideal since its quotient has equation \(bc=\pm M_1\), primitive
and irreducible. The hypersurface is normal by the hypersurface
criterion (its singular locus requires \(v_1=v_2=0\) and \(M_1=0\)),
so Nagata's criterion applies. Its only units are constants, as seen
from a positive grading (weight four on columns and one on \(y,r\)).
Its equivariant Picard groups are thus character groups.

\begin{lemma}\label{lem:graph-perturbation}
Let a complex torus \(T\) act linearly on a vector space \(V\), and let \(H\subset V\) be a closed invariant affine local complete intersection. Suppose that for a rational character \(\rho\) the semistable locus in \(H\) is nonempty, smooth and stable, with finite stabilizers. There is an arbitrarily small rational perturbation \(\rho'\) for which stable equals semistable on \(V\) and \(H^{ss}(\rho')=H^{ss}(\rho)\). In Webb's \(0+\) graph space of \([H/T]\), the two characters give the same evaluation and localization residue in every fixed class.
\end{lemma}
\begin{proof}
For a point of \(H\), take the cone generated by the weights of its nonzero coordinates in a weight basis of \(V\). Every semi-invariant on the closed invariant subscheme lifts to a semi-invariant of the same weight on the representation, since a torus is linearly reductive. Semistability therefore means that \(\rho\) belongs to this cone. Stability with finite stabilizer puts it in the interior in the full character space. Thus every cone occurring on \(H\) either contains a neighborhood of \(\rho\) or misses \(\rho\). There are finitely many cones, so all these membership tests persist on a common neighborhood. Choose \(\rho'\) there outside the proper spans of subsets of weights of \(V\). Every ambient cone containing \(\rho'\) now contains it in its interior and has full dimension. This proves the stability assertions. Rational characters are made integral by clearing denominators.

In Webb's graph space the source is a fixed weighted projective line. A representable map from this line to \([H/T]\) defines a graph quasimap precisely when, on each geometric fiber, the inverse image of the unstable locus is finite and misses the orbifold marking \cite[Definition~3.2.1 and Lemma~3.2.2]{Webb}. The common unstable locus identifies these functors in families, with their graph actions, evaluations at the marking and distinguished fixed loci. The universal map to the same quotient stack gives the same equivariant obstruction morphism. Its fixed part defines the virtual class, and the dual of its moving part is the virtual normal complex. The localization residues therefore agree \cite[\S\S3.3--3.4]{Webb}.
\end{proof}

Apply Lemma~\ref{lem:graph-perturbation} to the unextended hypersurface \(H\) and the old maximal torus. Taking \(N\) sufficiently large forces every \(r_l\ne0\) for the perturbed character as well. The product description on that open transfers the equality of semistable loci to \(H'\), and the same graph-space argument identifies its residues.
We apply Webb first to the torus hypersurface \(H'\subset U'\) with
the perturbed character, then to \(W'\subset H'\) for \(G'\) with
the original character \(\chi_N\). The diagram defining the refined pullback is \cite[\S5.1, (58)]{Webb}, and its graph-space comparison precedes evaluation pushforward in \cite[Lemma~5.2.1, (61)]{Webb}. For the degree terms used below in the
unit calculation and in the new junior directions all equation
degrees are \(I\)-nonnegative (no negative integral equation degree), and the ordinary multiplicative formula
of Corollary 1.1.8 applies on the relevant sectors.

\paragraph{Possible terms in the mirror shift.}
Write \(a_j\) for the degrees of the \(y_j\) characters, \(k_l\) for
the \(r_l\) degrees, and \(m\) for a lift to the diagonal torus of
\(\mathrm{SL}_2\). Put \(K=\sum_l k_l\),
\[
 b_l=c_l\cdot a+k_l,\qquad e_l'=b_l+b_{l+1},\qquad
 A=\sum_j a_j+K .
\]
The effective degrees have integral \(k_l\ge0\): along the stable
image each \(r_l\ne0\), its stabilizer acts trivially on that line,
and its pulled-back section is nonzero. The anticanonical character
is \((\theta,1,\ldots,1)\) since the equation characters cancel both
copies of each column character. It is positive on every nonzero
quasimap degree. To see this, take the support of the generic
semistable image and use the original Cox weights \(e_j,\theta+e_i\)
of its nonzero \(y_j,x_i\). The geometric chamber has nef cone
generated by the five \(\theta+e_i\) \cite[\S3.3]{CH}. Since
\(\theta=\frac16\sum_i(\theta+e_i)\), it is in the open chamber
of the chosen polarization, hence in the interior of this support
cone. Choose
strictly positive coefficients on this support, writing
\(\theta=\sum_j h_je_j+\sum_i d_i(\theta+e_i)\).
Then \(\sum_i d_i\le5/6\), by summing coordinates. In the extended
model each chord also has auxiliary character \(\eta_l+\eta_p\).
Its total contribution to each auxiliary coordinate is at most \(5/6\).
The coefficient left for each nonzero \(r_l\) is therefore at least
\(1/6\). Each semi-invariant used here pulls back to a nonzero section
on the generic component under consideration, so its degree there is
nonnegative. Summing over components gives \(A\ge K/6\).
The original stable support spans the old character space, and the
five \(r_l\) span the auxiliary directions. The strictly positive
coefficients thus place the anticanonical character in the interior
of every extended support cone. There are finitely many such cones,
so one can choose a rational \(\delta>0\) such that subtracting
\(\delta\chi_N\) leaves a character in each cone. Evaluating degrees
as above gives \(A\ge\delta\,\beta(\chi_N)\). Nonzero effective
degrees have positive polarization degree, its denominators are
bounded, and only finitely many effective classes occur at each such
degree \cite[\S2.3, Lemma~2.3 and Remark~2.9]{CCK}. Consequently
an upper bound on \(A\) leaves only finitely many classes even before
specializing the auxiliary variables.

In the normalized \(I\)-function, the power of \(z\) for a coefficient
of complex Chen--Ruan degree \(p\) is \(-A-p\), by the virtual-dimension
grading. Apart from the degree-zero unit, only ordinary degree zero
at \(A=1\), and the five junior sectors (age \(2/3\)) at \(A=1/3\),
can contribute through order \(z^{-1}\). Indeed the senior sectors
have age \(4/3\), the positive ordinary degrees are at least one,
and the powers of \(z\) are integral. To compute the ordinary unit
coefficient one can evaluate at a point with all \(y_j\ne0\).
Then \(a_j,k_l\) are nonnegative integers. At \(A=1\) one obtains
five old degrees \((a,k)=(e_j,0)\) of coefficient four and five
new degrees \((0,e_l)\) of coefficient one. For the latter \(b=e_l\);
the five column directions are pairwise distinct at a general point
(see Section~\ref{sec:webb-scalar}). A nonzero \(m\) would force the
four columns with \(b_i=0\) into one eigenline, so \(m=0\). The two edge factorials and
the column factorials are one. For \((e_j,0)\) there are two
columns with \(b_l=0\) which are independent at a general point,
again giving \(m=0\); the two edge degrees equal to two give four.

For each column \(l\), set the two incident chord coordinates and the three complementary \(y\)-coordinates nonzero, and set the other Cox coordinates to zero. The five nonzero weights sum to \(3\theta\) and form a matrix of determinant \(\pm3\). The consecutive minors are zero and the remaining skew matrix has rank two, so these are five distinct semistable orbits with stabilizer \(\mu_3\). They exhaust the five quotient points of \cite[\S3.3]{CH}.

At such a point let the nonzero chords \(x_i,x_j\) correspond to
\((l,p),(l,q)\), respectively. Their common column \(l\) labels the
sector.

\begin{lemma}\label{lem:junior-input}
At the junior sector labeled \(l\), the degree-\(A=1/3\) terms with \(k=0\) can occur only at \(a=e_s-(e_i+e_j)/3\), \(1\le s\le5\). With \(k\ne0\) the only term has \(k=e_l\), \(a=-(e_i+e_j)/3\), and its coefficient in the small \(I\)-function is the junior fundamental class divided by \(z\).
\end{lemma}
\begin{proof}
The three \(y_s\) with \(s\notin\{i,j\}\) are nonzero, and
the generator scales \(y_i,y_j\) by the same cube root. In this chart
the two vanishing \(y\)'s are local parameters on the stack, since the
remaining chord variables are eliminated by the Pfaffian equations
at two nonzero chords with common vertex. Directly from the five
characters, \(c_v\cdot(e_i+e_j)=1+\delta_{vl}\).
The involution on the inertia in the definition of \(I\) gives the
degree residues \(a_i=n_i-1/3,\ a_j=n_j-1/3\); the other three
degrees are \(a_s=n_s\in\mathbb Z_{\ge0}\). At \(A=1/3\) we have
\(\sum_s n_s=1-K\). The nonzero chord sections have respective
nonnegative integral degrees
\[
 n_i-(K-k_l-k_p),\qquad n_j-(K-k_l-k_q).
\]
In particular \(n_i,n_j\ge0\) and \(K\le1\). For \(K=0\), the old
five degrees have \(a=e_s-(e_i+e_j)/3\), one for each \(s\).
For \(K=1\), all \(n_s=0\); both chord inequalities then force
\(k=e_l\). This proves there are no mixed or higher auxiliary terms
in the junior shift.

At this new degree \(b_l=1/3\) and all the other column degrees are
\(-1/3\). Choose the lift of the inertia component such that
\(m\equiv1/3\bmod\mathbb Z\). Nonvanishing of the common column and
an outer column requires \(b_l-m\) and \(b_p+m\) to be nonnegative
integers, hence \(m=1/3\). The root \(2m=2/3\) cancels the single
positive nonintegral column factor \(b_l+m=2/3\). Each edge degree
is zero or \(-2/3\); the latter yields an empty product. The remaining
negative fractional degrees also give empty products. The degree-one
factor of \(r_l\) contributes \(1/z\). Thus the coefficient is precisely
the junior fundamental class divided by \(z\). The Weyl-conjugate lift
gives its pullback on the other component, without doubling this
coefficient. The centralizer of this order-three element is the
maximal torus, so restriction to the chosen lift introduces no
additional integration over flag directions.
\end{proof}

Some of the five old degrees have a negative integral equation degree.
To compute their coefficients we keep the fixed cycle on the graph space
until we have applied the refined pullback at each of the two cuts.

\begin{proposition}\label{prop:old-junior}
Let \(i,j\) be the two chord indices incident to column \(l\). In the
small \(I\)-function, the contribution of
\(k=0,\ a=e_s-(e_i+e_j)/3\) to the coefficient of \(t^{1/3}\)
at the \(l\)-th junior sector is
\[
   (1+\delta_{si}+\delta_{sj})\,z^{-1}\unit_l .
\]
In particular, the five old degrees contribute \(7z^{-1}\unit_l\) in total.
\end{proposition}
\begin{proof}
\emph{The lift and its fixed coordinates.}
Choose the diagonal lift \(m\equiv1/3\bmod\ZZ\) as in
Lemma~\ref{lem:junior-input}. Since \(k=0\), the character degrees are
\[
   b_v=c_v\cdot a=c_{vs}-(1+\delta_{vl})/3 ,
\]
where \(c_{vs}\) is the \(s\)-th entry of \(c_v\).
The integral column weights are \(b_l-m\) and \(b_v+m\) for \(v\ne l\).
For the two incident chords \((l,p),(l,q)\) to be nonzero at evaluation,
the three degrees \(n=b_l-m,\ n_p=b_p+m,\ n_q=b_q+m\) must be
nonnegative. The chord degrees give
\[
              n+n_p=\delta_{si},\qquad n+n_q=\delta_{sj}.
\]
At least one right side vanishes. Hence \(n=0\), \(m=b_l\), and both
outer entries have the indicated nonnegative degrees.

For a torus acting on a vector space, the distinguished fixed graph
component is the quotient of the stable coordinate locus supported on
characters of nonnegative integral degree. Its virtual class is its
fundamental class \cite[Corollary~5.2 and Proposition~5.3]{CCK}.
Indeed, each such character supplies the coefficient of a single fixed
monomial section on the weighted source line. Here the nonzero chord
values force \(v_l=(0,u)\), \(v_p=(X_p,0)\), \(v_q=(X_q,0)\) with
\(u,X_p,X_q\) invertible. The five \(r\)'s and the three complementary
\(y\)'s are also invertible. The two remaining \(y\)'s have nonintegral
degrees and vanish. Apart from the eleven units, the only possible
coordinates are \(X_v\) at the two neighbors \(v=l\pm1\), present
exactly when \(b_v+m\ge0\). Setting these neighbor entries to zero
gives a stable evaluation in the specified chord chart. The fixed
monomials with these values realize the chosen lift. Their degrees
have denominator three and give order-three source isotropy.

\emph{The two refined pullbacks.}
Webb's fixed section retains precisely the equations of nonnegative
integral degree \cite[(58), Lemma~5.1.6]{Webb}. Each \(M_w\)
vanishes on our chart because its total exponent in \(y_i,y_j\) is
\(2+\delta_{wl}+\delta_{w+1,l}>0\). Only the two edges at \(l\)
have integral degree. For the edge joining \(l\) to \(v\), that degree
is \(b_l+b_v=m+b_v\), exactly the degree of the available neighbor
entry. The retained equation is therefore \(\pm uX_v=0\).
Over the ring of the eleven units each cut removes an independent
coordinate. Multiplication by that coordinate is injective, and
its quotient is the polynomial ring in the remaining coordinates.
The refined pullback consequently gives the fundamental class of
the zero locus with multiplicity one. A stage with no retained
equations acts by the identity.

For this lift write \(F_U,F_H\) for the torus fixed graph loci of
\(U',H'\) at the perturbed character. Lemma~\ref{lem:graph-perturbation}
identifies \(F_H\), its evaluation and its residue for the two
characters. At the original character the open immersion
\(j_F:F_H^0\hookrightarrow F_H\) selects \(G'\)-stable evaluations.
Write \(F_W^0\) for the corresponding locus for \(W'\)
\cite[\S4.3]{Webb}. The two Cartesian squares below are instances of
\cite[(58)]{Webb}. The right vertical arrows are the fixed sections
induced by \(F_1\) and by \(F_2,\ldots,F_5\) in their respective
bundles of retained equations. The bottom arrows are the zero sections.
\[
\begin{tikzcd}[column sep=large,row sep=1.4em]
 F_H \arrow[r,hook] \arrow[d,hook] & F_U \arrow[d,"s_1"] \\
 F_U \arrow[r,"0"'] & E_1^{\rm fix}
\end{tikzcd}
\qquad
\begin{tikzcd}[column sep=large,row sep=1.4em]
 F_W^0 \arrow[r,hook] \arrow[d,hook] & F_H^0 \arrow[d,"s_{2,\ldots,5}"] \\
 F_H^0 \arrow[r,"0"'] & E_{2,\ldots,5}^{\rm fix}
\end{tikzcd}
\]
The left square gives the first refined pullback on \(F_H\)
\cite[Lemma~5.2.1, (61)]{Webb}. Since \(F_H\) is closed in \(F_U\),
an open subset of \(F_U\) induces \(F_H^0\) on \(F_H\). Restricting
the left square to that open gives \(j_F^*\) of the first pullback
by open base change. The right square then cuts
the remaining fixed equations on \(F_H^0\). Only after this cut do
we push forward along evaluation and apply the inertia involution,
as in \cite[Theorem~1.1.7, (7)]{Webb}. The moving Euler factors
commute with the two pullbacks \cite[Lemma~A.2.1]{Webb}.
For example, when \(l=1,s=3\),
the degrees of \(F_1,F_5\) are \(0,-1\). The first cut imposes
\(-uX_2=0\). In the second, both \(X_5\) and its equation are absent.
This effective lift would be lost by imposing nonnegativity on every
equation degree before taking the fixed part.

\emph{Evaluation and the scalar factor.}
The eleven remaining entries form a torus. In its stabilizer the
five \(r\)'s fix the auxiliary factors and the three complementary
\(y\)'s fix the corresponding \(T_0\)-factors. The chord weights
\(\theta+e_i,\theta+e_j\) give
\(t_i^2t_j=t_it_j^2=1\), so \(t_i=t_j\in\mu_3\).
The common-column unit fixes the diagonal \(\mathrm{SL}_2\)-factor
uniquely. Thus the weight map between the two eleven-dimensional tori
is an isogeny, hence is surjective in the fppf topology. The quotient is \(B\mu_3\), and
evaluation by the chord minors induces the identity on the common
stabilizer coordinate \(t_i=t_j\). Its pushforward to the unrigidified
sector has multiplicity one. The two distinct diagonal eigenvalues
have torus centralizer, so the conjugate ordering belongs to the
other component of the torus pullback.

All character Chern classes vanish rationally on \(B\mu_3\).
Write \(C^\circ(d)\) for the resulting moving factor of degree \(d\).
For \(d>0\) it is the product of \((hz)^{-1}\) over
\(0<h\le d\), \(h-d\in\ZZ\). For \(d\le0\) it is the product of
\(hz\) over \(d<h<0\), \(h-d\in\ZZ\). The two root degrees
\(\pm2m\) are nonintegral, so their factors have the same form.
With the powers of \(z\) retained, the four groups of factors give
\[
 R_{ls}=
 \underbrace{\prod_{j'=1}^5 C^\circ(a_{j'})}_{Y}\,
 \underbrace{\prod_{v=1}^5 C^\circ(b_v+m)C^\circ(b_v-m)}_{V}
 \underbrace{\prod_{v=1}^5 C^\circ(e'_v)^{-1}}_{E}\,
 \underbrace{\bigl(C^\circ(2m)C^\circ(-2m)\bigr)^{-1}}_{D}.
\]
Here \(Y,V\) come from the graph residue of the ambient toric
presentation, \(E\) from the five equations, and \(D\) from the two
roots (see \cite[Proposition~5.3]{CCK} and \cite[Theorem~1.1.7]{Webb}).
The auxiliary coordinates have degree zero.

\noindent\begin{minipage}{\linewidth}
For \(l=1\) the two
incident chord indices are \(1,2\). The columns \(Y,V,E,D\) give the four scalar factors at \(z=1\).
Before specialization their product has \(z\)-degree \(-1/3-2/3=-1\) by the grading.
\[
\begin{array}{c@{\quad}r@{\quad}c@{\quad}r@{\quad}r@{\quad}r@{\quad}r@{\quad}c}
\toprule
s&3m&(e'_1,e'_5)&Y&V&E&D&zR_{1s}\\
\midrule
1& 1&(1,0) &3/2&27/2&4/27&2/3&2\\
2& 1&(0,1) &3/2&27/2&4/27&2/3&2\\
3&-2&(0,-1)&1&-729/64&16/243&-4/3&1\\
4& 1&(1,1) &1&27/2&1/9&2/3&1\\
5&-2&(-1,0)&1&-729/64&16/243&-4/3&1\\
\bottomrule
\end{array}
\]
\end{minipage}

For instance, the third lift has \(3b=(-2,2,2,2,-1)\).
Its edge degrees in cyclic order are \((0,4/3,4/3,1/3,-1)\).
At \(z=1\) we have \(C^\circ(-4/3)=-1/3\), \(C^\circ(4/3)=9/4\),
and \(C^\circ(1/3)=3\). Hence the column product is
\((-1/3)(9/4)^3\cdot3=-729/64\), and the inverse equation product is
\((4/9)^2/3=16/243\). The inverse root product is
\(\bigl((-1/3)(9/4)\bigr)^{-1}=-4/3\). The two minus signs cancel.
Restoring the power of \(z\) gives \(z^{-1}\unit_1\). Rotation of the column pentagon permutes its five named chords. It carries the two incident chords to the incident pair at the new column, giving the stated coefficients in every sector.
\end{proof}

Write \(\lambda_l\) for the sum of the five old coefficients
at the \(l\)-th junior sector after putting \(q_1=\cdots=q_5=t\).
Proposition~\ref{prop:old-junior} gives \(\lambda_l=7\) for every \(l\). We keep the symbol \(\lambda_l\) to exhibit its role in the change of variables and to recover its value independently in Section~\ref{sec:comparison-proof}. Substitute \(q_r^{k}=
t^{K}\prod_l s_l^{k_l}\), so an extended term has scalar monomial
\(t^{A}\prod_l s_l^{k_l}\). The nonzero \(r_l\) trivialize their
line bundles on the stable quotient, hence a stable map to the
quotient has \(k_l=0\). For the normalization, let \(r\) be the
order of the stabilizer at the output marking, viewed as a locally
constant function on the inertia. Sultani--Webb \cite[Appendix~A.1]{SW}
identify \(I_{\rm Zhou}=rI_{\rm Webb}\) and
\(J_{\rm std}(v)=r^{-1}J_{\rm Zhou}(rv)\). For Zhou's theorem choose
a sufficiently divisible positive multiple of the integral
polarization so that its semi-invariant ring is generated in degree
one over degree zero. Scaling the polarization by \(m>0\) replaces
\(\epsilon\) by \(m\epsilon\) for the original polarization and
preserves the \(0+\) chamber \cite[\S1.2]{Zhou}. Hence
\cite[Theorem~1.12.2]{Zhou} gives the wall-crossing to the stable-map \(J\)-function.
For positive degree \(\beta\) its input is \(\mu_\beta(-z)\), where
\(\mu_\beta(z)=[zI_{\mathrm{Zhou},\beta}(z)]_{\ge0}\) denotes the
polynomial part in \(z\). The grading above makes this part constant
in \(z\), so the insertion is primary. Converting the input and the
\(J\)-function by the same sector factor \(r\) gives the Webb normalization.
Indeed, for rigidification
\(\varpi:I\mathcal X\longrightarrow\overline I\mathcal X\), the
corresponding rigidified series is \(r\varpi_*I_{\rm Webb}\)
(Webb, Remark 3.4.5). The pushforward from \(B\mu_3\) to the
rigidified point has degree \(1/3\). The resulting junior class has
coefficient one in the rational-cohomology identification and the
pairing of Oneto--Petracci, \S3.1, equations (2)--(3).
Equation (5) of \cite{OP} gives \(J_{\rm OP}/z=J_{\rm std}\) for primary
input. The \(z^{-1}\) input in these standard coordinates is
consequently
\[
   t\Big(20+\sum_l s_l\Big)\mathbf 1+
   t^{1/3}\sum_l(\lambda_l+s_l)\mathbf 1_l .
\]
The curve-degree bounds above justify these substitutions
in the positive anticanonical completion, including substitutions by
constant \(s_l\). Thus \(s_l=\xi_l-\lambda_l\) realizes any prescribed coefficients \(\xi_l\) in common-column order, and the origin is \(s_l=-\lambda_l\)
for every \(l\). The map on Novikov degrees restricts characters to the stable quotient \cite[\S2.2.3]{SW}; all auxiliary characters restrict trivially there and the determinant character restricts to \(-K_\X\). Degrees with the same anticanonical pairing are summed just as in \eqref{eq:gw}. Each stable-map term with curve degree
\(-K_X\cdot\beta\) and \(j\) junior insertions has total exponent
\(-K_X\cdot\beta+j/3\) in \(t\).
The string equation removes the unit input by multiplying the unit
component at \(z=1\) by
\(\exp[-t(20+\sum_l s_l)]\), before regularizing coefficients.

\section{The scalar quasimap residue}\label{sec:webb-scalar}

Let $a_j$ and $k_l$ be the degrees of the characters of the $y_j$ and
the auxiliary coordinates $r_l$, respectively. Put
\[
 D=\sum_j a_j+\sum_l k_l,\qquad
 b_i=c_i\cdot a+k_i,\qquad e_i=b_i+b_{i+1}.
\]
Thus $D$ pairs the degree with the determinant of the tangent complex.
A monomial of this degree is specialized to $t^D\prod_l s_l^{k_l}$.
Write $I$ for the small quasimap series, with leading term $1$.
The evaluation defining its unit component can be made at a general
ordinary point. Choose this point with all $y_j,r_l$ and all ten
minors nonzero. For example, with \(y_j=r_l=1\), the five columns
\((1,0),(0,1),(-1,1),(2,-3),(-1/3,1)\) have the prescribed consecutive determinants and all chord determinants nonzero.

At an ordinary evaluation all degrees $a_j,k_l$ and every
diagonal $\mathrm{SL}_2$ lift $m$ are integral. Since a coordinate of
negative degree has no section, $a_j,k_l\ge0$. Thus every equation
degree $e_i$ is nonnegative.

For a nonnegative integer vector $b$ define
\[
 {\cal W}(b)=\lim_{h\to0}\sum_{|m|\le b_{(2)}}
 \frac{m+h}{h}\prod_{i=1}^5
 \frac{1}{\Gamma(1+b_i+m+h)\Gamma(1+b_i-m-h)},
\]
where $b_{(2)}$ is the second smallest entry, counted with
multiplicity. The poles at $h=0$ cancel in the sum over $m$ and $-m$.

\begin{proposition}\label{prop:webb-unit}
At $z=1$ the unit component of $I$ is
\[
 I_{\rm unit}(t,s)=
 \sum_{a,k\in\mathbb Z_{\ge0}^5}
 \frac{t^{|a|+|k|}\prod_l s_l^{k_l}}{\prod_j a_j!\prod_l k_l!}
 {\cal W}(b)\prod_i e_i! .
\]
\end{proposition}
\begin{proof}
Use the two complete-intersection formulas at the polarizations
constructed above. In the present degrees each cut is $I$-nonnegative
in the sense of \cite[\S1.1.2]{Webb}. Consequently
\cite[Corollaries 1.1.8 and 1.1.9(1)]{Webb} replace the fixed-locus
Gysin maps by ordinary refined pullbacks. These commute with the open
restriction to $G$-stable evaluations. The virtual contribution of the
two cuts is thus the product of the factors for their five weights.
Forgetting any extra line-bundle degrees sums the components over
their common character degrees, as in \cite[Theorem 1.1.7]{Webb};
the displayed specialization factors through these characters. On the smooth \(G'\)-stable locus the derivative of the cuts is surjective, and it stays surjective on the subspaces fixed by a finite stabilizer. Hence refined pullback gives the fundamental class of the appropriate inertia component.

Over the chosen evaluation point the five $y$ and the five $r$
characters have zero first Chern class. They give the denominator
$\prod a_j!k_j!$. The five cuts give $\prod e_i!$. Write $h$ for
the Chern root of the positive diagonal character, measured in units
of $z$. The column weights are $b_i+m,b_i-m$ with Chern roots $h,-h$.
For an integral degree $d$, Webb's coordinate factor at $z=1$ is
$\Gamma(1+H)/\Gamma(1+H+d)$ for Chern root $H$. If $d<0$ this
formula includes its zero factor $H$.

If $m>0$, a negative degree $b_i-m$ forces the corresponding column
to lie in the positive eigenline of the lifted torus. The five
directions at the chosen point are distinct. Hence two negative
degrees give an empty evaluation fiber. With exactly one negative
degree one chooses its column as eigenline, and with no negative
degrees the eigenline can be general. In either case the other
eigenline can be chosen complementary. The fixed quasimap exists:
multiply each allowed nonzero coordinate of the chosen configuration
by the monomial of its degree with all zeros at the basepoint. The
homogeneity of each determinant equation makes this a quasimap to
the complete intersection. Interchanging the two rows deals with
$m<0$. These are exactly the lifts with $|m|\le b_{(2)}$.

Let \(c_{a,k}\) be the aggregate scalar at the chosen point for
character degrees \((a,k)\), and set
\[
 P_{a,k}=\frac{\prod_i e_i!}{\prod_j a_j!\prod_l k_l!},\qquad
 T_m(h)=\prod_i\frac{\Gamma(1+h)\Gamma(1-h)}
 {\Gamma(1+b_i+m+h)\Gamma(1+b_i-m-h)} .
\]
Use the equality of \cite[Corollaries~1.1.8 and 1.1.9(1), (9)]{Webb} after
multiplication by the positive root \(2h\), as in
\cite[Remark~2.2.4]{Webb}. For the two opposite roots the numerator
left at the lift \(m\) is \((-1)^{2m}(2h+2m)=2(h+m)\), since \(m\)
is integral. Now restrict to the fiber over the chosen point. This
fiber \(\mathrm{SL}_2/T_{\rm diag}\) parametrizes ordered pairs of
distinct lines in \(\mathbb C^2\). Projection to the first line is
an affine-line bundle over \(\mathbb P^1\), and its rational Chow ring
is \(\mathbb Q[h]/(h^2)\), with \(h\) the hyperplane class up to sign.
Only the scalar from the base survives restriction. The resulting
identity in this ring is
\[
 2h\,c_{a,k}=2P_{a,k}\sum_{|m|\le b_{(2)}}(m+h)T_m(h)
 \pmod {h^2}.
\]
All terms on the right are regular at zero. Their constant terms
cancel since \(T_{-m}(0)=T_m(0)\). The map taking a scalar \(c\)
to \(2hc\) is injective, so comparison of linear coefficients
determines \(c_{a,k}\). The common numerator
\([\Gamma(1+h)\Gamma(1-h)]^5=1+O(h^2)\) does not affect this
coefficient. By the defining limit this gives
\(c_{a,k}=P_{a,k}{\cal W}(b)\).
\end{proof}

For example, take \(a_1=k_4=1\) and all other entries zero. Then
\(b=(1,1,1,1,0)\), \(P_{a,k}=8\), and the lifts are \(0,\pm1\).
The Gamma recurrence gives \(T_0(0)=1\),
\(T_1(h)=-h/16+O(h^2)\), and \(T_{-1}(h)=T_1(-h)\). The three
contributions are \(8,-1/2,-1/2\), giving \(c_{a,k}=7\).

\section{A Weyl sum for the pentagon constant terms}\label{sec:whipple}
For the remaining constant-term calculation subtract one from the preceding column, weight and Laurent indices. In particular \(a_0\) here is the degree denoted by \(a_1\) in Section~\ref{sec:five-extended}. Use the torus coordinates \(x,y\) within this section, independently of the sector parameters \(x_i\). The five pentagon variables in this indexing are
\[
 (u_0,u_1,u_2,u_3,u_4)=
 \left(x,y,\frac{1+y}{x},\frac{1+x+y}{xy},\frac{1+x}{y}\right).
\]
For a complex tuple \(\boldsymbol b\), let \(F_{\boldsymbol b}\) be the entire function below. When all \(b_i\) lie in \(\ZZ+\eta\), with \(\eta\in\{0,\tfrac12\}\), let \(W_\eta\) denote the sum of derivatives on that lattice. Thus
\[
 F_{\boldsymbol b}(z)=\prod_{i=0}^4
  \frac1{\Gamma(1+b_i+z)\Gamma(1+b_i-z)},\qquad
 W_\eta(\boldsymbol b)=\sum_{m\in\ZZ+\eta}
   \left.\frac{d}{dz}\bigl(zF_{\boldsymbol b}(z)\bigr)\right|_{z=m}.
\]
For \(|m|>\max_i|b_i|\), one reciprocal Gamma factor from each pair vanishes. The derivative sum thus has finite support. To relate \(W=W_0\) to Proposition~\ref{prop:webb-unit}, take \(b_i\) nonnegative and integral, and put \(G(z)=zF_{\boldsymbol b}(z)\). If \(|m|>b_{(2)}\), at least two entries satisfy \(b_i<|m|\), even when some \(b_i\) coincide. Two reciprocal Gamma factors then vanish, so \(G(m)=G'(m)=0\). On the remaining finite interval,
\[
 \sum_{|m|\le b_{(2)}}\frac{G(m+h)}{h}
 =\frac{1}{h}\sum_{|m|\le b_{(2)}}G(m)
   +\sum_{|m|\le b_{(2)}}G'(m)+O(h).
\]
The first sum is zero because \(G\) is odd. Taking \(h\to0\) therefore gives exactly \(W(\boldsymbol b)=\mathcal W(\boldsymbol b)\), including terms with a single vanishing reciprocal Gamma factor. The five exponents used below are
\begin{equation}\label{eq:edge-weights}
 (e_0,e_1,e_2,e_3,e_4)
 =(b_4+b_0,\ b_2+b_3,\ b_0+b_1,\ b_3+b_4,\ b_1+b_2).
\end{equation}
\begin{theorem}\label{thm:whipple}
For every \(\boldsymbol b\in\ZZ_{\ge0}^5\),
\[
 \CT\prod_{i=0}^4u_i^{e_i}
   =W(\boldsymbol b)\prod_{i=0}^4(b_i+b_{i+1})!,
 \qquad b_5=b_0 .
\]
\end{theorem}
We first evaluate the derivative sum, allowing the half-integral parameters that will occur for general pentagon monomials.

\begin{lemma}\label{lem:finite-weyl}
Write \(\boldsymbol b=(B,p,q,r,s)\) with entries in \(\ZZ+\eta\). Suppose the sum of any two entries in distinct positions is nonnegative. Then
\begin{equation}\label{eq:whipple-positive}
 \begin{aligned}
 &\ (p+q)!(r+s)!(p+B)!(q+B)!\,(-1)^{2\eta} W_\eta(\boldsymbol b)\\
 &\qquad=\sum_{j=0}^{B+r}
 \frac{\binom{p+q+j}{j}(p+q)!}
 {(p-B+j)!(q-B+j)!(B+r-j)!(B+s-j)!}.
 \end{aligned}
\end{equation}
Here the reciprocal factorial of a negative integer is zero.
\end{lemma}
\begin{proof}
Let \(B'=B-\epsilon\),
\(r'=r+\epsilon\), \(\xi=-B+\epsilon\), and
\(\boldsymbol b'=(B',p,q,r',s)\). Set
\[
 L(\epsilon)=\sum_{m=-B}^{r}(m+\epsilon)F_{\boldsymbol b'}(m+\epsilon).
\]
Here \(m\) runs in unit steps in \(\ZZ+\eta\). Then \(L'(0)=W_\eta(\boldsymbol b)\). Indeed we can extend the sum to the
symmetric lattice interval \([-M,M]\cap(\ZZ+\eta)\), \(M=\max_i|b_i|\). Outside \([-B,r]\)
one of \(1/\Gamma(1+B+m)\) and \(1/\Gamma(1+r-m)\) vanishes identically.
The derivative from varying \(B,r\) sums to zero, since
\(m(-\partial_B+\partial_r)F_{\boldsymbol b}(m)\) is odd in \(m\).
The derivative from varying the argument is the defining sum for \(W_\eta\).

Set \(a=2\xi\), \(b=\xi-p\), \(c=\xi-q\), \(d=\xi-r'\), \(e=\xi-s\).
After \(m=k-B\), the Gamma recurrence gives
\[
 L(\epsilon)=\xi F_{\boldsymbol b'}(\xi)\,
 {}_6F_5\!\left(\begin{matrix}a,1+a/2,b,c,d,e\\
              a/2,1+a-b,1+a-c,1+a-d,1+a-e\end{matrix};-1\right).
\]
Here \({}_pF_q(\boldsymbol a;\boldsymbol b;z)\) denotes the sum of \(z^j\prod_i(a_i)_j/(j!\prod_i(b_i)_j)\), with \((v)_j=v(v+1)\cdots(v+j-1)\) and \((v)_0=1\). Here \(B'=-\xi\) supplies the upper parameter \(a\) and the factorial \(k!\);
the ratio \((\xi+k)/\xi\) supplies the pair \(1+a/2,a/2\).
Since \(d=-B-r\), the series terminates. Whipple's transformation
\cite[\S4.4, formula (2)]{Bailey} replaces its hypergeometric factor by
\[
 \frac{\Gamma(1+a-d)\Gamma(1+a-e)}{\Gamma(1+a)\Gamma(1+a-d-e)}
 {}_3F_2\!\left(\begin{matrix}1+a-b-c,d,e\\1+a-b,1+a-c\end{matrix};1\right).
\]
Write \(N=B+r\). Both sums terminate at \(N\) and
\(\Re(1+a-d-e)=1+r+s+\Re\epsilon>0\) near zero. The lower
parameters on the left are \(\xi,1+\xi+p,1+\xi+q,1+2\xi+N,1+\xi+s\);
those on the right are among them. Each is a nonconstant affine
function of \(\epsilon\), so the finitely many denominator factors
through order \(N\) are nonzero on a sufficiently small punctured
disc. We can cancel there and extend the resulting identity to zero.
In particular,
\[
 \frac{\xi}{\Gamma(1+2\xi)\Gamma(1-2\xi)}
   =\frac{\sin(2\pi\xi)}{2\pi}.
\]
Cancelling the Gamma factors
in each term gives
\[
\begin{aligned}
 L(\epsilon)
 &=\frac{\sin(2\pi\xi)}{2\pi\,
       \Gamma(1+r'+s)\Gamma(1+p-\xi)\Gamma(1+q-\xi)}
 \\[-2pt]
 &\quad{}\times\sum_{j=0}^{B+r}
 \frac{(1+p+q)_j}{j!\,\Gamma(1+\xi+p+j)\Gamma(1+\xi+q+j)}
 \frac{1}{\Gamma(1+r'-\xi-j)\Gamma(1+s-\xi-j)} .
\end{aligned}
\]
The normalized sine vanishes at \(\epsilon=0\) and its other factors are regular there. Since \(\xi=-B+\epsilon\), its derivative contributes \(\cos(2\pi B)=(-1)^{2\eta}\). Evaluating the remaining factors at zero gives \eqref{eq:whipple-positive}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:whipple}]
Let \(R=b_1+b_3\) and \(S=b_1+b_4\).
In the displayed cluster coordinates,
\[
\begin{aligned}
 \CT\prod u_i^{e_i}
  &=[x^Ry^S](1+y)^{e_2}(1+x+y)^{e_3}(1+x)^{e_4}\\
  &=\sum_{k=0}^{e_3}\binom{e_3}{k}\binom{e_2}{S-k}
                          \binom{e_4+e_3-k}{R}.
\end{aligned}
\]
To obtain the second line, take \(y^k\) from the middle factor with coefficient \(\binom{e_3}{k}(1+x)^{e_3-k}\). Put
\((B,p,q,r,s)=(b_3,b_1,b_2,b_4,b_0)\). Then \(R=p+B\), \(S=p+r\), and the five exponents in order are \(r+s,q+B,p+s,B+r,p+q\).
With \(j=B+r-k\), the three binomials become
\[
 \binom{B+r}{j}\binom{p+s}{p-B+j}\binom{p+q+j}{p+B}.
\]
Divide their product by \(\prod_i e_i!\) and cancel the factorials. The resulting summand is
\[
 \frac{1}{(r+s)!(q+B)!(p+B)!}\,
 \frac{\binom{p+q+j}{j}}
 {(p-B+j)!(q-B+j)!(B+r-j)!(B+s-j)!}.
\]
A negative factorial argument gives zero, exactly when a binomial selection is impossible. Summing over \(0\le j\le B+r\) gives \(W(\boldsymbol b)\) by \eqref{eq:whipple-positive} at \(\eta=0\). Multiplying back by \(\prod_i e_i!=\prod_i(b_i+b_{i+1})!\) proves the theorem.
\end{proof}

\begin{proposition}\label{prop:all-pentagon}
Given any \(\boldsymbol e\in\ZZ_{\ge0}^5\), solve \eqref{eq:edge-weights} for \(\boldsymbol b\). The solution is unique and its entries lie in a common coset \(\ZZ+\eta\), where \(\eta=0\) or \(1/2\) according as \(\sum e_i\) is even or odd. Then
\[
 \CT\prod_i u_i^{e_i}=(-1)^{2\eta}\Bigl(\prod_i e_i!\Bigr)W_\eta(\boldsymbol b).
\]
This constant term is positive if and only if \(b_i+b_j\ge0\) for every pair of distinct indices.
\end{proposition}
\begin{proof}
Set \((t_0,t_1,t_2,t_3,t_4)=(e_2,e_4,e_1,e_3,e_0)\). The equations are \(t_i=b_i+b_{i+1}\), so
\[
 2b_i=t_i-t_{i+1}+t_{i+2}-t_{i+3}+t_{i+4}.
\]
This proves uniqueness, existence and the parity assertion.

If some pair sum is negative, its indices are nonadjacent because all \(t_i\ge0\). A cyclic shift places this pair at indices \(1,3\). By \eqref{eq:edge-weights} this only cyclically reindexes the \(u_i\), which preserves the constant term by Section~\ref{sec:coeff}. The polynomial coefficient in the proof of Theorem~\ref{thm:whipple} then requires the negative \(x\)-exponent \(R=b_1+b_3\), so it vanishes. For any \(m\in\ZZ+\eta\), at least two of \(b_1\pm m,b_3\pm m\) are negative integers. Indeed, if one entry is at least \(|m|\), the other is less than \(-|m|\), and otherwise each contributes a negative integer. The corresponding reciprocal Gamma factors have a zero of total order at least two. Hence every derivative in \(W_\eta\) vanishes as well.

Suppose all distinct pair sums are nonnegative. Put \((B,p,q,r,s)=(b_3,b_1,b_2,b_4,b_0)\). The binomial extraction and the substitution \(j=e_3-k\) in the proof of Theorem~\ref{thm:whipple} use only the integer edge sums and the indices \(R,S\). They therefore give the same factorial expression for these \(\boldsymbol b\). Lemma~\ref{lem:finite-weyl} supplies the sign. A term in \eqref{eq:whipple-positive} is positive precisely for an integer \(j\) with
\[
 \max(0,B-p,B-q)\le j\le\min(B+r,B+s).
\]
Each lower bound is at most each upper bound by the pair-sum hypothesis, and both endpoints are integers. This proves positivity.
\end{proof}

For example, \(e_i=1\) for all \(i\) gives \(b_i=1/2\). The only nonzero derivatives are those at \(m=\pm1/2\), both equal to \(-3/2\). The sign in Proposition~\ref{prop:all-pentagon} gives \(3\), also the coefficient of \(xy\) in \((1+y)(1+x+y)(1+x)\).

For \(\boldsymbol a\in\ZZ_{\ge0}^5\) put
\[
\begin{aligned}
 \boldsymbol b={}&(a_0+a_1+a_3,\ a_0+a_2+a_3,\ a_0+a_2+a_4,\\
                 &\hspace{34mm}a_1+a_2+a_4,\ a_1+a_3+a_4).
\end{aligned}
\]
Work in \(\mathbb Q(x,y)\), where each of the five \(u_i\) is nonzero
as a rational function. The exchange relation \(1+u_i=u_{i-1}u_{i+1}\) gives
\[
 P_i=\frac{(1+u_i)^2(1+u_{i+1})^2}{u_i u_{i+1}}
     =u_{i-1}^2u_i u_{i+1}u_{i+2}^2 .
\]
The expression on the right belongs to \(\mathbb Q[x^{\pm1},y^{\pm1}]\).
It defines \(P_i\) on the whole torus, including points where
\(u_i u_{i+1}=0\). Taking products in this Laurent ring gives
\(\prod_iP_i^{a_i}=\prod_i u_i^{e_i}\).
Theorem~\ref{thm:whipple} evaluates these constant terms in every multidegree.

\section{Proof of the period identity}\label{sec:comparison-proof}
Use zero-based cyclic indices for the five columns and the five Laurent functions in this section, as in Section~\ref{sec:whipple}. Coordinate \(k_l\) of the auxiliary degree increases \(b_l\) by one. Its multiplier in the constant term of Theorem~\ref{thm:whipple} is
\[
 U_l=u_{2l}u_{2l+2}=1+u_{2l+1}.
\]
Thus the common column \(l\) of a pair of active chords is associated to Laurent index \(\nu(l)=2l+1\pmod5\). Increasing \(a_j\) by one multiplies the integrand by \(P_j\), as computed at the end of Section~\ref{sec:whipple}. The cyclic exchange relations give
\[
 \begin{aligned}
 P_j &=(1+u_j)(1+u_{j+1})(1+u_{j+3}),\\
 \sum_jP_j&=20+\sum_j u_j u_{j+1}+7\sum_j u_j .
 \end{aligned}
\]
Indeed the two nonadjacent pairs in the expansion of \(P_j\) reduce to \(1+u_{j-1}\) and \(1+u_{j+2}\), and the triple reduces to \(1+u_j+u_{j+1}\).

The degree-two curve count identifies the cyclic labels. It also gives an independent way to recover the translations from the linear terms of a quadratic polynomial.

\begin{lemma}\label{lem:translation}
Let \(Q(x)=c+\ell^{\mathsf T}x+\frac12 x^{\mathsf T}Hx\) over a field of characteristic zero, with \(H\) symmetric and the coordinates labeled. The linear coefficients of \(Q(x+\lambda)\) determine \(\lambda\) modulo \(\ker H\). The full polynomial determines it modulo \(\ker H\cap\ker\ell^{\mathsf T}\).
\end{lemma}
\begin{proof}
The vector of linear coefficients is \(\ell+H\lambda\). If \(H\delta=0\), translating once more by \(\delta\) changes only the constant term, by \(\ell^{\mathsf T}\delta\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Substitute the constant-term identity into Proposition~\ref{prop:webb-unit} and sum first over the two nonnegative degree vectors. The factorials give the exponential generating function
\[
 I_{\rm unit}(t,s)=
 \CT\exp\!\left(t\sum_jP_j+t\sum_l s_l U_l\right).
\]
Each coefficient involves only finitely many degrees, so this identity is formal. In Laurent-index order, write \(\sigma_{\nu(l)}=s_l\), and let \(\lambda_{\nu(l)}\) be the old shift of the sector attached to column \(l\). Put \(\boldsymbol 7=(7,7,7,7,7)\). Then
\[
 e^{-t(20+\sum_l s_l)}I_{\rm unit}(t,s)
     =\CT\exp(t f_{\boldsymbol7+\boldsymbol\sigma}).
\]
By the wall-crossing formula and the string equation in Section~\ref{sec:five-extended}, the left side is the unit component of the normalized \(J\)-function with sector parameters \(\boldsymbol\lambda+\boldsymbol\sigma\). Pairing the \(J\)-function with \(\pt\) at \(z=1\) selects its ordinary unit component. For a nonzero class \(\beta\) with \(k\) junior insertions, the grading calculation following \eqref{eq:gw} selects \(\psi^{d-2}\) from \(1/(z(z-\psi))\). Each junior input carries \(t^{1/3}\), so this term occurs at degree \(d=-K_X\cdot\beta+k/3\) in \(t\). The \(k\) primary inputs carry the factor \(1/k!\) from the \(J\)-function. Degree-zero maps with twisted markings are supported at quotient points and miss a general ordinary point. This recovers the coefficients of \eqref{eq:gw} before multiplication by \(d!\). On the Laurent side the exponential supplies \(\CT(f^d)/d!\) at degree \(d\), where \(f=f_{\boldsymbol7+\boldsymbol\sigma}\). Applying the same regularization on both sides gives
\begin{equation}\label{eq:translated}
 \widehat G_{\X}(\boldsymbol\lambda+\boldsymbol\sigma;t)
       =\pi_{f_{\boldsymbol7+\boldsymbol\sigma}}(t).
\end{equation}
At this stage \(\nu(l)\) records the Laurent slot assigned to the
sector of column \(l\). Its relation to the cyclic order of the five
contracted curves is still to be determined. To find it, take the
part of \([t^2]\) homogeneous of degree two in \(\boldsymbol\sigma\);
both translations disappear. On the left, Theorem~\ref{thm:quadratic}
gives coefficient two for a pair of nonadjacent contracted curves
and zero for an adjacent pair. On the right, the constant-term
calculation in Section~\ref{sec:coeff} gives the same two tests in
Laurent order. Thus the slot assignment preserves the five nonedges
and hence also the five edges. The two cyclic orders agree up to
rotation and reflection.

In the matched labels the coefficient of \(\sigma_j t^2\) on the
left of \eqref{eq:translated} is \(2(1+\lambda_{j-2}+\lambda_{j+2})\);
on the right it is \(2(1+7+7)=30\). Consequently
\(\delta_j=\lambda_j-7\) satisfies
\(\delta_{j-2}+\delta_{j+2}=0\) for all \(j\). This is the kernel equation in Lemma~\ref{lem:translation}. Moving four steps around the pentagon reverses the sign, and five such moves return to the same vertex. Thus every \(\delta_j=0\). Replacing \(\boldsymbol7+\boldsymbol\sigma\) by \(\boldsymbol x\) in \eqref{eq:translated} proves the assertion for arbitrary parameters.
\end{proof}

\section{The untwisted cubic coefficient}\label{sec:cubic}
With no twisted insertions, degree three introduces the first cotangent-line condition. Fix a general point \(q\) in the smooth locus and a general line \(\ell_q\subset T_qX\). On the evaluation fiber over \(q\), projecting the differential of a stable map at its ordinary mark to \(T_qX/\ell_q\) gives a section of the cotangent line tensored with this fixed one-dimensional space. Its first Chern class computes \(\psi\) there \cite[\S8.3]{AGV}. At an immersed marking the section vanishes exactly when the tangent line is \(\ell_q\). A contracted or ramified marking also gives a zero, so the boundary of the evaluation fiber must be considered.

\begin{theorem}\label{thm:cubic}
The untwisted point descendant and the corresponding regularized coefficient are
\[
 \sum_{A(\beta)=3}\langle\pt\,\psi\rangle^\X_{0,1,\beta}=10,
 \qquad [t^3]\GW(\boldsymbol0;t)=60 .
\]
\end{theorem}
We prove the theorem in three steps. We first restrict the possible curves through a general tangent direction. They lie in five linear systems, each of which becomes the system of plane sections of a singular cubic surface. A calculation in its tangent planes then counts two maps in each class.

\begin{lemma}\label{lem:caps}
A stable map of degree \(A(\beta)=3\), with one ordinary marking and no other markings, can satisfy the projected differential condition at a general \((q,\ell_q)\) only if its source is irreducible and it maps birationally to a curve in the smooth locus of \(X\). For its image \(B\) on \(S\) one has \(h=6,\ M=3\).
\end{lemma}
\begin{proof}
If a branch meets \(D'_i\) with multiplicity \(j\), its coarse exceptional normal coordinate is a unit times the \(j\)-th power of a parameter. In the local quotient chart in the proof of Lemma~\ref{lem:degree-two-maps} that coordinate is a cube. Taking the cubic root after passage to the stacky parameter gives character \(j\bmod 3\); an ordinary branch requires \(3\mid j\).

Cut a tail off the domain at a node, treating the preimage of that node as a marking on the tail. On each component of its normalization the degree of an orbifold line bundle is its coarse degree plus the sum of its fractional weights. At each internal node the two weights are opposite modulo integers by balancing. Thus only the new marking contributes to the fractional part of the degree of \(\det T_{\X}\) on the tail. If the branch of the main component has character \(j\in\{1,2\}\), the tail uses the inverse element of \(\mu_3\). The determinant of the scalar tangent representation has weight two, so the tail degree satisfies
\[
 A_{\rm tail}\equiv-\frac{2j}{3}\equiv\frac{j}{3}\pmod{\ZZ}.
\] In the first case the degree is at least \(4/3\): a degree-\(1/3\) tail would cover a \(g(E_j)\) once and would need another stacky marking or positive subtree at its other end. In the second case the lower bound \(2/3\) suffices. With only the ordinary marking on the whole curve, a forced stacky contact always needs a positive tail.

If the marking at \(q\) lies on a contracted tree, at least two branches leaving that tree have positive degree and pass through \(q\). Cutting them off at \(q\) gives ordinary exterior markings and hence integral degrees. Each costs at least \(4/3\) by Lemma~\ref{lem:degrees} (or has degree greater than two), and thus at least two. This exceeds the available degree three. The component carrying the marking is therefore nonconstant. A multiple cover through \(q\) could only double a conic of degree \(4/3\), leaving \(1/3\) for tails. Over each of the two distinct transverse quotient contacts a cover of degree two has a branch of multiplicity one or two, neither divisible by three. The two attachments lead to disjoint positive subtrees, each costing at least \(1/3\).

Use \(2M\le h\) and \((2h-M)/3\le3\) for the birational image. Then \(2\le h\le6\). For \(h\le4\) the classes in Lemma~\ref{lem:degrees} still exhaust the possibilities, since that list used only \(h\) and adjunction. The curves are smooth at \(q\). The five conic pencils for \(h=2\) supply only finitely many directions there. For \(h=3,\ M=0\), the three simple contacts cost more than the remaining degree one. For \(M=1\) the vertex cuts each plane net to a pencil. A general direction avoids its members through \(q\).

For \(h=4,\ M=0\), some boundary contact has order one or two since \(B=H-J\) meets each boundary line at most twice. The remaining \(1/3\) cannot support the corresponding tail. For \(M=1\) the residual boundary intersection on \(Y\) is two and the remaining degree for tails is \(2/3\). It must all be contact of order two at one point, which requires \(J\) itself to be in the pentagon. Indeed, only then does \(B\cdot D_i=2\) for some \(i\), namely \(D_i=J\). The two other positive intersections have degree one and meet at the required vertex away from \(J\). On the quadric model for \(|H-J|\) used above, \(J\) maps to a curve of degree two. More explicitly, with \(J=e_4\) the two pencils both have degree one on it, so its image is a smooth conic. The image of the prescribed vertex \(v\) lies off the conic: it is a corner of the two image ruling lines and the contraction is an isomorphism near that corner. Restricting the plane net of hyperplanes through \(v\) to the conic gives the complete system \(|\mathcal O_{\PP^1}(2)|\), since the unique plane containing the conic misses \(v\) (its intersection with the quadric is precisely the conic). Tangent sections form the discriminant conic of this net. The qualifying curves thus vary in dimension at most one. For \(M=2\) only the five pencils already described are possible. A general \(q\) and direction avoid these one-dimensional families.

For \(h=5\), one has \(M=1\) or \(2\). Each boundary intersection on \(S\) is at most two. In fact \(B^2\ge3\) and Hodge index on \(H^\perp\) gives
\[
 |B\cdot D_i-1|^2\le (5-B^2)(6/5)\le 12/5 .
\]
With \(M=1\) no degree remains for tails. The residual intersection of total degree three cannot be supported with multiplicities divisible by three on each branch, since all five intersection numbers are at most two. With \(M=2\) one simple contact remains and only \(1/3\) is available. This eliminates \(h=5\) independently of possible singularities of \(B\) at the mark.

Finally \(h=6\) forces \(M=3\). The strict transform has zero intersection with each \(D'_i\), since the sum of the residual intersections is zero. The map uses its entire degree on the main component, avoids quotient points, and has no contracted subtree by stability.
\end{proof}

\begin{lemma}\label{lem:cubicmodel}
The curves of Lemma~\ref{lem:caps} belong to five classes. For each class, its linear system on \(Y\) is the pullback of hyperplane sections from a cubic surface \(Z\subset\PP^3\) with two \(A_2\) points and one \(A_1\) point.
\end{lemma}
\begin{proof}
Let \(m_i\) be the multiplicity at \(D_i\cap D_{i+1}\), so \(\sum m_i=3\). Disjointness from the \(D'_i\) gives \(B\cdot D_i=m_{i-1}+m_i\). In the basis of the five boundary classes over \(\mathbb Q\), their intersection matrix has diagonal entries \(-1\), entries \(1\) for adjacent pairs and zero elsewhere. Its inverse has diagonal entries \(-1\) and entries \(1\) at cyclic distance two. Thus the self-intersection of the strict transform on \(Y\) is
\[
 \widetilde B^2=-3\sum_i m_i^2+6\sum_i m_im_{i+2}.
\]
Up to pentagon symmetry, the multiplicities are a single three, a two and a one at adjacent or nonadjacent vertices, or three ones at consecutive or nonconsecutive vertices. Their respective squares are \(-27,-15,-3,-3,3\). Adjunction and \(-K_Y\cdot\widetilde B=3\) require \(\widetilde B^2\ge1\). The five nonconsecutive triples of distinct vertices remain.

For each such triple exactly one \(D_i\) has \(B\cdot D_i=2\) and the others have intersection one. There is a unique line \(J\) outside the pentagon meeting that \(D_i\). Intersecting with the boundary basis shows \(B=H+J\). Blow down \(J\) on \(S\), then blow up the three selected vertices to form \(W\); \(J\) misses those vertices. Equivalently \(Y\to W\) contracts \(J\) and the two unselected exceptional curves. The pullback of \(-K_W\) is \(\widetilde B\), of square three.

For any irreducible curve \(C\) on \(S\) besides \(J\) and the pentagon, the intersection of this pullback with its strict transform is at least \(H\cdot C/2>0\), by the same vertex multiplicity estimate and \(J\cdot C\ge0\). The three selected exceptional curves have intersection one. This proves that \(-K_W\) is nef and big and that precisely the five images of the \(D'_i\) have intersection zero. They are smooth rational \((-2)\)-curves by adjunction. Contracting the two unselected vertex curves joins adjacent boundary components in two disjoint pairs, and contracting \(J\) touches only the remaining boundary curve. Consequently the configuration is \(A_2+A_2+A_1\). The anticanonical theorem for weak del Pezzo surfaces contracts these curves and embeds the resulting surface as a cubic in \(\PP^3\) \cite[Theorem~8.3.2]{Dolg}. All blowdown centers from \(Y\to W\) lie on the contracted configuration. A plane section missing the three singularities therefore gives the same curve on the smooth locus of \(X\).
\end{proof}

The remaining plane-section calculation depends only on the singularity type of the cubic.

\begin{lemma}\label{lem:cubic-normal}
A normal complex cubic surface with singularities \(2A_2+A_1\) admits projective coordinates in which its equation is
\[
 XYZ+W^2(W+Z)=0 .
\]
\end{lemma}
\begin{proof}
Move the two \(A_2\) points to \([1:0:0:0]\) and
\([0:1:0:0]\). The equation has the form \(XYZ+XQ_1(Z,W)+YQ_2(Z,W)+C(Z,W)\),
after choosing the linear coefficient of \(XY\) as \(Z\). This coefficient
is nonzero since otherwise every first derivative would vanish along
the line joining the two points. The tangent cone at the first point
has equation \(YZ+Q_1(Z,W)=0\). Its rank is two, so the coefficient
of \(W^2\) in \(Q_1\) vanishes. The same argument at the second point
gives \(Z\mid Q_2\). Thus \(Z\) divides both quadratics, and linear
shifts of \(X,Y\) put the equation in the form \(F=XYZ+C(Z,W)=0\),
with a new binary cubic \(C\).

Irreducibility gives \(C(0,1)\ne0\), since otherwise \(Z\) would
divide \(F\). Hence \(Z=0\) forces \(W=0\) on the surface. On this
line \(F_Z=XY\), so the only singular points of the surface with \(Z=0\) are the
two specified \(A_2\) points. The \(A_1\) point therefore lies in the
chart \(Z=1\), where singular points of \(xy+C(1,w)=0\) have \(x=y=0\)
and \(w\) a multiple root of \(C(1,w)\). A triple root would give a
rank-two tangent cone, whereas an \(A_1\) point has rank three.
The root is thus double and the remaining root is simple. An affine
change of \(w\) places them at \(0\) and \(-1\), respectively.
Rescaling \(X\) absorbs the nonzero leading coefficient and gives the
displayed cubic.
\end{proof}

\begin{proposition}\label{prop:cubic-pencil}
On a cubic \(Z\) as in Lemma~\ref{lem:cubic-normal}, fix a general smooth point \(q\) and a general direction \(\ell_q\subset T_qZ\). Exactly two planes cut out integral rational curves contained in \(Z_{\rm sm}\), smooth at \(q\) with tangent \(\ell_q\). Each has one ordinary node away from \(q\). The tangent plane to \(Z\) at \(q\) cuts out a curve with an ordinary node at \(q\), whose two tangent directions both differ from \(\ell_q\).
\end{proposition}
\begin{proof}
Use the coordinates of Lemma~\ref{lem:cubic-normal}. Write \(c(w)=w^2(w+1)\), so \(xy=-c(w)\) in this chart. Scale \(x,y\) inversely to put \(q=(1,-c(r),r)\), and write a tangent vector as \((s,d,1)\), where \(d=sc(r)-c'(r)\). Except for one member, the planes containing the tangent line have equations
\[
 y=-c(r)+d(w-r)+\lambda\bigl(x-1-s(w-r)\bigr).
\]
Put \(A=-c(r)-rd-\lambda(1-sr)\), \(B=d-\lambda s\). Their sections have affine equation
\(\lambda x^2+(A+Bw)x+c(w)=0\). For \(\lambda\ne0\) this is a double cover of the \(w\)-line with discriminant \(\Delta(w)=(A+Bw)^2-4\lambda c(w)\). A repeated root is detected by
\[
 \operatorname{disc}_{w}\Delta
 =16\lambda A^2\bigl((B^2-4\lambda)^2-AB^3+36\lambda AB-27\lambda A^2\bigr).
\]
The planes \(\lambda=0,\infty\), and \(A=0\) pass through a singular point of \(Z\). Their sections therefore meet the singular locus. The plane \(\lambda=c(r)\) is tangent at \(q\). To remove this member set \(v=\lambda-c(r)\) and expand \(\Delta\) in \(w-r\). Its constant and linear coefficients are
\[
 v^2,\qquad 2v\bigl(s(\lambda+c(r))-c'(r)\bigr).
\]
Every term of the cubic discriminant contains the constant
coefficient or the square of the linear coefficient. Thus \(v^2\)
divides the discriminant. For general \(r,s\) the factors
\(\lambda A^2\) are nonzero at \(v=0\), as the specialization below
also verifies. We may divide the quartic by \(v^2\).

The residual quadratic has two admissible simple roots for general \(q,\ell_q\). For an explicit test, take \(r=2,\ s=3\); the full discriminant is
\[
 16\lambda(\lambda-12)^2(5\lambda-52)^2
 (216\lambda^2-2367\lambda+4000).
\]
The last factor has degree two and distinct roots away from all
excluded values. At the same sample the tangent cone of the
tangent-plane section is \(12\,dx^2-16\,dx\,dw+7\,dw^2\);
it has two distinct lines and takes value \(67\) at \((3,1)\).
The leading coefficient and discriminant of the residual quadratic,
its resultants with the excluded factors, and the two tangent-cone
tests are therefore nonzero on a common open set. The chart of
point--direction pairs used here has parameters \(x(q)\ne0,r,s\)
before scaling \(x(q)\) to one, so it is irreducible and this open
set is dense. At either residual root, a triple root of \(\Delta\)
would yield a multiple zero of the parameter discriminant: after
centering the cubic at that root, its last three coefficients would
all vanish there. Thus \(\Delta\) has one double and one simple root.
Completing the square gives the local equation
\((2\lambda x+A+Bw)^2=\Delta(w)\), with an ordinary node at the
double root. The section is irreducible since \(\Delta\) has odd degree. At infinity its single point \([1:\lambda:0:0]\) is smooth on the plane section, as the coefficient of \(Z\) in its local equation is nonzero. Thus it is a nodal rational cubic, immersed at the marking. All smooth plane cubic sections have genus one and are excluded.

\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cubic}]
The five cubic models of Lemma~\ref{lem:cubicmodel} are isomorphic to \(X\) near a general \(q\). The five open conditions of Proposition~\ref{prop:cubic-pencil} therefore hold simultaneously for a general point and tangent direction. Lemma~\ref{lem:caps} requires the image to avoid the quotient points. In each class a plane through a singularity of its cubic model has an exceptional component in its pullback, so it cannot give such an irreducible member. A section singular at \(q\) lies in the tangent plane, and neither of its two branches has the required direction. This leaves the two sections counted by the proposition.

The normalization of each nodal section is an immersion of \(\PP^1\) into the smooth locus of \(X\). Its normal line has degree \(3-2=1\). Hence \(H^1(\PP^1,f^*T_\X)=0\), and evaluation at the marking is transverse to \(q\). After fixing \(q\), a normal section vanishing at the mark changes the tangent direction by its first derivative. For \(\mathcal O(1)\) this derivative is an isomorphism on the one-dimensional space of such sections. Each of the two solutions contributes one to the Euler class on the point-incidence virtual cycle. Lemma~\ref{lem:caps} excludes zeros elsewhere, and the maps have trivial stabilizers. The five classes give \(5\cdot2=10\), followed by the factor \(3!\) in \eqref{eq:gw}.
\end{proof}

\section{A differential equation for the untwisted Laurent period}\label{sec:pf}
Set \(H_0=f_{\boldsymbol0}\), \(S_0=\sum_i u_i\), and \(\theta=t\,d/dt\). We give an equation with polynomial coefficients that uniquely specifies the series \(\pi_{H_0}\) at the origin. By Theorem~\ref{thm:main} it also determines the untwisted regularized quantum period from its constant coefficient.

Put \(J=zw((S_0)_z(H_0)_w-(S_0)_w(H_0)_z)\), and introduce the polynomial
\begin{align*}
 F(s,h)={}&-4s^5-4s^4+(28h+104)s^3+(h^2+48h+160)s^2\\
 &-(48h^2+370h+700)s-4h^3-140h^2-800h-1375 .
\end{align*}
Substitution of the five Laurent expressions gives \(J^2=F(S_0,H_0)\). Its discriminant in \(s\) is
\[
 -256(h^2-15h+25)^5(27h^3+162h^2+209h-205).
\]
Thus for general \(h\) the smooth compactification of \(y^2=F(s,h)\) has genus two. The genus here refers to an auxiliary double cover for the symmetric specialization. For the generic mirror curve see \cite[Example~7.10]{GS}. This auxiliary curve receives a map from the level curve \(H_0=h\) via \((S_0,J)\).

\begin{proposition}\label{prop:pf}
Let \(g(h)=h^{-1}\pi_{H_0}(1/h)\). Then \(\sum_{k=0}^4 L_k(h)g^{(k)}(h)=0\). Its leading coefficient is
\[
 L_4=-(h^2-15h+25)(27h^3+162h^2+209h-205)
                       (352h^3+2780h^2-53100h-304125).
\]
The remaining coefficients are specified below. With this normalization the equation in \(t\) is
\begin{equation}\label{eq:euler}
 \mathcal D y=\sum_{k=0}^4(-1)^k t^{k+4}L_k(1/t)
          \prod_{j=1}^k(\theta+j)y=0 .
\end{equation}
Its unique solution in \(\CC[[t]]\) with \(y(0)=1\) is \(\pi_{H_0}(t)\).
\end{proposition}

For \(0\le k\le3\), write \(L_k(h)=c_k\sum_{i=0}^{k+4} b_{ki}h^{k+4-i}\). The lists give the \(b_{ki}\) in order, continued on the next line of the same row.
\[
\begin{array}{r@{\quad}r@{\qquad}l}
 k&c_k& (b_{k0},\ldots,b_{k,k+4})\\ \midrule
 0&-840&(44,\ 410,\ -13300,\ -119875,\ 213750)\\
 1&-24&(12540,\ 89686,\ -3392810,\ -15031575,\\
 &&\quad 94750500,\ 145492500)\\
 2&-3&(120032,\ 549204,\ -31244184,\ -55698505,\\
 &&\quad1258772400,\ 2874239250,\ -96502500)\\
 3&1&(-114048,\ -205956,\ 30092352,\ 10569725,\\
 &&\quad -1551464500,\ -4071576250,\ 2148537500,\ 7844850000)
\end{array}
\]

\begin{lemma}\label{lem:residue-cycle}
For \(|h|\) sufficiently large there is a closed cycle \(\gamma_h\) on the smooth compactification of \(y^2=F(s,h)\) such that \(g(h)=-(2\pi i)^{-1}\int_{\gamma_h}ds/y\).
\end{lemma}
\begin{proof}
For \(0<r<1\), integrate \(d\log z\wedge d\log w/(h-H_0)\) on the product of the circles \(|z|=r,\ |w|=1\), normalized by \((2\pi i)^{-2}\). Expansion at \(h=\infty\) gives \(g(h)\). As a Laurent polynomial in \(w\), the extreme terms of \(H_0\) are \((1+z)^2/(z w^2)\) and \(w^2/z\). Both coefficients are nonzero on the \(z\)-circle. For sufficiently large \(|h|\), the equation \(H_0=h\) has two simple roots inside the \(w\)-circle and two outside, uniformly in \(z\). This follows by rescaling \(w\) by \(h^{-1/2}\) at zero and by \(h^{1/2}\) at infinity. The integrand is regular in \(w\) at zero. The two inner residues give a sum of forms \(-dz/(zw(H_0)_w)\). On the level curve this is \(-dS_0/J\). Following both roots around the \(z\)-circle gives a closed cycle, even if the two sheets are interchanged. The simple roots vary locally continuously with \(h\), so these cycles form a locally continuous family. Its image on the genus-two curve represents \(g(h)\) as a period of \(-ds/y\), up to the factor \((2\pi i)^{-1}\).

\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:pf}]
By Lemma~\ref{lem:residue-cycle} it suffices to find an exact differential for the indicated linear combination of derivatives of \(ds/y\), then check the recurrence at \(t=0\). Put \(K_0=1\) and
\[
 K_{j+1}=F\,\partial_hK_j-(j+\tfrac12)F_hK_j .
\]
Then \(\partial_h^j(F^{-1/2})=K_j/F^{j+1/2}\). The following polynomial reduction verifies that the proposed linear combination is exact. All operations take place in \(\mathbb Q[h][s]\). Write \([s^a]R\) for the coefficient of \(s^a\).
\[
\begin{array}{ll}
 R\gets\sum_{j=0}^4 L_j K_j F^{4-j}, & B\gets0,\\
 \text{for }m=16,15,\ldots,0: &\\[-2pt]
 \qquad b\gets [s^{m+4}]R/(70-4m), & B\gets B+b s^m,\\
 \qquad R\gets R-b\bigl(F\,\partial_s(s^m)-\tfrac72 F_s s^m\bigr).&
\end{array}
\]
The input has degree at most twenty in \(s\); the divisor \(70-4m\) is the leading coefficient of the indicated reduction term. Substituting the displayed \(F\) and \(L_j\) gives \(([s^0]R,[s^1]R,[s^2]R,[s^3]R)=(0,0,0,0)\) after the loop. This is a finite polynomial identity and yields
\[
 \sum_{j=0}^4 L_j\,\partial_h^j(ds/y)=d_s(B/F^{7/2}).
\]
Fix a smooth fiber with \(|h|\) large. On this fiber perturb a cycle
representing \(\gamma_h\) away from the ramification points and the
point at infinity. Its projected paths in the \(s\)-plane still
avoid the branch values for all nearby \(h\). Lift these same paths
by continuation from the original sheets. The lifts remain closed
as a cycle and give the locally transported homology class from
Lemma~\ref{lem:residue-cycle}. We can now differentiate the integrals
along fixed projected paths, taking \(\partial_h\) with \(s\) fixed.
The primitive \(B/y^7\) is single-valued along the lifted cycle, so
the integral of its differential is zero. This proves the equation
for \(g\).

Write \(y(t)=\pi_{H_0}(t)\), so \(g(h)=t y(t)\) for \(t=1/h\). Since \(d/dh=-t\theta\) and \(\theta(t^a v)=t^a(\theta+a)v\), induction gives
\[
 g^{(k)}(h)=(-1)^k t^{k+1}(\theta+1)\cdots(\theta+k)y(t).
\]
Multiplying the equation for \(g\) by \(t^3\) now gives \eqref{eq:euler}. Each \(t^{k+4}L_k(1/t)\) is a polynomial because \(\deg L_k=k+4\). The coefficient of \(t^0\) in the operator, viewed as a polynomial in \(\theta\) with all powers of \(t\) on the left, is
\[
 P_0(\theta)=-1056\,\theta^2(3\theta-4)(3\theta-2).
\]
For every positive integer \(n\) one has \(P_0(n)\ne0\). Coefficient extraction at \(t^n\) thus determines \([t^n]y\) from the preceding coefficients. The Laurent integral furnishes a solution with constant coefficient one.
\end{proof}

\section{Applications and limits of the method}\label{sec:scope}

\paragraph{Other Laurent periods in the pentagon variables.}
Use the zero-based indexing of Section~\ref{sec:whipple}. Let \(g\) be any polynomial in \(u_0,\ldots,u_4\), with coefficients in a commutative \(\mathbb Q\)-algebra. For every \(d\), expand the finite product \(g^d\) and apply Proposition~\ref{prop:all-pentagon} to each monomial. This computes the entire classical period \(\sum_{d\ge0}\CT(g^d)t^d\), including cases outside the linear family \(f_{\boldsymbol x}\). For instance, with \(U_l=1+u_{2l+1}\) as in Section~\ref{sec:comparison-proof}, take \(g=U_0^2 U_1\). In the chart of Section~\ref{sec:whipple},
\[
 g=\frac{(1+x)(1+y)^3}{xy},\qquad
 \CT(g^d)=[x^dy^d](1+x)^d(1+y)^{3d}=\binom{3d}{d}.
\]
Its constant term is \(3\), while each member of the normalized family \(f_{\boldsymbol x}\) has constant term zero. The order-four operator of Section~\ref{sec:pf} was derived for \(f_{\boldsymbol0}\) from its particular quadratic cover and polynomial \(F\).

\paragraph{Perturbing the polarization on a fixed quotient.}
Lemma~\ref{lem:graph-perturbation} applies in other dimensions and for other torus representations. For example, let \(T=(\CC^*)^2\) act on \((x,u_1,u_2,v_1,v_2)\) with respective weights \((1,0)\) on \(x\), \((1,1)\) on each \(u_i\), and \((1,-1)\) on each \(v_i\). Take
\[
 H=\{u_1v_1+u_2v_2=x^2\}.
\]
For \(\rho=(1,0)\), a nonzero point of the \(x\)-axis is strictly semistable in the ambient space. On \(H\), \(x\ne0\) forces both \(u\ne0\) and \(v\ne0\). If \(x=0\), the support cone contains \(\rho\) precisely when these same two conditions hold. Thus \(H^{ss}(\rho)=\{u\ne0,\ v\ne0\}\cap H\). The gradient of the defining equation is nonzero there, and the two independent weights \((1,\pm1)\) span a cone containing \(\rho\) in its interior. This open is smooth and stable. For \(\rho'=(N,1)\), \(N>1\), the support test gives the same open on \(H\), and every ambient semistable point is stable. The lemma identifies the two distinguished graph residues of \(H\) degree by degree. To deduce a mirror theorem for another target one must still verify its regular cuts and stability hypotheses, compute its sector inputs and identify its scalar series with a Laurent period. For \(X_{5,5/3}\), Sections~\ref{sec:five-extended}--\ref{sec:comparison-proof} supply those ingredients.

\paragraph{When a quadratic coefficient determines the mirror shift.}
Suppose the Hessian of the quadratic coefficient is a nonzero scalar
multiple of the adjacency matrix of an \(m\)-cycle, \(m\ge3\). For a
kernel vector \(a\) one has \(a_{j+2}=-a_j\), hence period four.
If \(4\nmid m\), its period divides \(\gcd(m,4)\le2\), forcing
\(a=0\). Thus once a translated period identity is known, its linear
coefficients recover the shift, for instance on a six-cycle. If
\(4\mid m\), the repeating vector \((1,0,-1,0)\) lies in the kernel
and has zero sum. For a uniform linear coefficient even the full
quadratic is constant along this direction by Lemma~\ref{lem:translation}.

\section*{Use of AI}
The author used OpenAI Codex to explore proof strategies, assist with symbolic computations and formal checks, check references, and draft and revise the manuscript. The author takes full responsibility for the contents of this paper.

\clearpage
\begingroup
\small

\medskip
\noindent\begin{minipage}{\textwidth}
\small\raggedright
\textbf{Yexu Xing}\\
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}
\end{document}